\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\IfFileExists{libertine.sty}{\usepackage[tt=false,type1=true]{libertine}}{\usepackage{lmodern}}
\IfFileExists{zi4.sty}{\usepackage[varqu]{zi4}}{}
\IfFileExists{libertine.sty}{\IfFileExists{newtxmath.sty}{\usepackage[libertine]{newtxmath}}{}}{\IfFileExists{newtxmath.sty}{\usepackage{newtxmath}}{}}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,parskip,needspace,placeins}
\usepackage{enumitem,booktabs,array,float,subcaption}
\usepackage[ruled,vlined,linesnumbered,norelsize]{algorithm2e}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.geometric,positioning,fit,backgrounds,calc,decorations.pathreplacing}
\definecolor{ForestGreen}{rgb}{0.1333,0.5451,0.1333}
\definecolor{DarkRed}{rgb}{0.65,0,0}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=DarkRed,urlcolor=cyan,citecolor=ForestGreen,
 pdftitle={Nonuniform Buy-at-Bulk Network Design: Tight Approximation and LP Integrality Gap},
 pdfauthor={Iman Gholami, MohammadTaghi Hajiaghayi}}
\usepackage[nameinlink]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\makeatletter
\theoremstyle{plain}
\newtheorem*{rep@theorem}{\rep@title}
\newcommand{\newreptheorem}[2]{%
  \newenvironment{rep#1}[2][]{%
    \def\rep@title{#2~\ref*{##2}}%
    \if\relax\detokenize{##1}\relax
      \def\rep@start{\begin{rep@theorem}}%
    \else
      \def\rep@start{\begin{rep@theorem}[##1]}%
    \fi
    \rep@start}%
    {\end{rep@theorem}}}
\makeatother
\newreptheorem{theorem}{Theorem}
\newreptheorem{corollary}{Corollary}
\newreptheorem{proposition}{Proposition}
\newreptheorem{lemma}{Lemma}

\DeclareMathOperator{\LP}{LP}
\DeclareMathOperator{\OPT}{OPT}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\relevel}{rel}
\DeclareMathOperator{\deadline}{dead}

\DeclareRobustCommand{\FullRef}[2]{\hyperref[#2]{#1}}

\tikzset{
  triangle/.style args={#1}{
    insert path={
        ++(90:1.2*#1)
      -- ++($(90:-1.2*#1)+(210:1.2*#1)$)
      -- ++($(210:-1.2*#1)+(330:1.2*#1)$)
      -- cycle
    }
  },
  pentagon/.style args={#1}{
    insert path={
      ++(90:1.05*#1)
      -- ++($(90:-1.05*#1)+(162:1.05*#1)$)
      -- ++($(162:-1.05*#1)+(234:1.05*#1)$)
      -- ++($(234:-1.05*#1)+(306:1.05*#1)$)
      -- ++($(306:-1.05*#1)+(18:1.05*#1)$)
      -- cycle
    }
  },
  square/.style args={#1}{
    insert path={
        ++(45:1.1*#1)
      -- ++($(45:-1.1*#1)+(135:1.1*#1)$)
      -- ++($(135:-1.1*#1)+(225:1.1*#1)$)
      -- ++($(225:-1.1*#1)+(315:1.1*#1)$)
      -- cycle
    }
  },
  star/.style args={#1}{
    insert path={
      ++(90:1.1*#1)
      \foreach \a in {90,162,234,306,378} {
        -- ++($(\a:-1.1*#1) + (\a+36:0.5*#1)$)
        -- ++($(\a+36:-0.5*#1) + (\a+72:1.1*#1)$)
      }
      -- cycle
    }
  },
  center arc/.style args={#1:#2:#3}{
    insert path={+ (#1:#3) arc (#1:#1+#2:#3)}
  }
}


\title{Nonuniform Buy-at-Bulk Network Design:\\ Tight Approximation and LP Integrality Gap}
\author{Iman Gholami\thanks{University of Maryland. Email: \texttt{igholami@umd.edu}.}
\and MohammadTaghi Hajiaghayi\thanks{University of Maryland. Email: \texttt{hajiagha@umd.edu}.}}
\date{}

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\maketitle
\thispagestyle{empty}
\begin{abstract}
In nonuniform buy-at-bulk network design, $h$ arbitrary terminal pairs with
positive rational demands are routed in an undirected graph. Its vertices and
edges carry independent nonnegative rational buying prices (paid once per used
resource) and rental lengths (paid per unit of traffic). We give a deterministic
strongly polynomial $O(\log h)$-approximation algorithm for this unrestricted
node-and-edge problem. The algorithm rounds any feasible rational solution to
the natural affine multicommodity flow LP, bounding total buying cost and every
request's path length by $O(\log h)$ times their fractional values
while preserving zero buying and individual length budgets exactly.

We prove a matching $\Omega(\log h)$ integrality-gap lower bound for the natural
LP already on edge-only common-sink instances (allowing unequal positive rational
demands) whose positive-price edges form a single path. The same construction
yields an $\Omega(\log h)$ gap for the bidirected rooted cost-distance LP of
Chekuri, Khanna, and Naor (2001), answering their question negatively. Together
with Set Cover hardness for node buying costs, these results settle the
$\Theta(\log h)$ integrality gap of both LPs and, unless $\mathsf{P}=\mathsf{NP}$,
the $\Theta(\log h)$ approximation order of the node-and-edge model. Simultaneous
rounding also yields deterministic $O(\log h)$-approximations for prescribed
length or hop budgets, priority Steiner tree and forest, finite affine menus,
integer cables, and oracle-given concave or subadditive cost functions.
\end{abstract}

\end{titlepage}
\hypersetup{pageanchor=true}

\section{Introduction}\label{sec:intro}
Network design balances two distinct costs. Installing a router or link incurs a
fixed upfront investment paid once regardless of how many connections share it,
whereas sending traffic across that resource incurs a usage cost proportional to
traffic volume. Consolidating demands onto shared infrastructure reduces upfront
cost, yet long detours make usage cost too high for heavy demands.

We study nonuniform multicommodity buy-at-bulk network design. Given an
undirected graph $G=(V,E)$ with $n=|V|$ vertices and $h$ terminal pairs
$(s_i,t_i)$ ($i\in\{1,\dots,h\}$) carrying positive rational demands $\delta_i>0$,
each resource (vertex, edge, or both) has a nonnegative rational \emph{buying
price} $b$ and a nonnegative rational \emph{rental length} $\ell$. A solution
selects one simple $s_i$--$t_i$ path $P_i$ per request and pays
\begin{equation*}
  \underbrace{b\Bigl(\bigcup_{i=1}^h P_i\Bigr)}_{\text{buying paid once}}
  + \underbrace{\sum_{i=1}^h \delta_i \ell(P_i)}_{\text{rental paid by every demand}},
\end{equation*}
paying each used resource's buying price once while charging each request its
demand times its path length. Buying a resource never removes its rental length.
Terminal pairs need not share a root, demands can vary arbitrarily, and buying
prices and lengths can be unrelated on vertices and edges.

The edge-to-node reduction (\Cref{lem:node-reduction}) moves each edge's
buying price and rental length to a new vertex by subdividing the edge.
The two new edges have zero price and length. This
preserves each route's length and the total buying cost of any path family.

Let $\mathcal P_i$ be the set of simple $s_i$--$t_i$ paths for each request $i$,
and let $a$ range over vertices and edges. The natural affine LP
(\Cref{def:natural-lp}) is
\begin{align*}
  \min\quad &\sum_a b_a x_a
    + \sum_{i=1}^h \delta_i \sum_{P\in\mathcal P_i} \ell(P)f_{iP} \\
  \text{subject to}\quad
  &\sum_{P\in\mathcal P_i} f_{iP}=1 &&\text{for each request }i,\\
  &\sum_{P\in\mathcal P_i:\,a\in P} f_{iP}\le x_a
    &&\text{for each request }i\text{ and resource }a,\\
  &0\le x_a\le 1 &&\text{for each resource }a,\\
  &f_{iP}\ge 0 &&\text{for each request }i\text{ and path }P\in\mathcal P_i.
\end{align*}
Here $x_a$ is the fractional opening of $a$, and $f_{iP}$ is the share of
request $i$'s unit flow on $P$. Imposing the opening bound separately per
request lets many requests share one opening. For a feasible solution, let
$B=\sum_a b_a x_a$ be its fractional buying cost and let
$D_i=\sum_{P\in\mathcal P_i}\ell(P)f_{iP}$ be request $i$'s mean length, so its
total cost is $B+\sum_i\delta_i D_i$. The reduction also preserves this LP
exactly, including $B$ and every $D_i$.

Charikar and Karagiozova~\cite{CK05} gave the first nontrivial approximation
for arbitrary terminal pairs. Their randomized greedy algorithm for edge costs
achieved $\exp(O(\sqrt{\log h\log\log h}))$ for unit demands, multiplied by
$O(\log(2D))$ for positive integer demands with maximum $D$.

Chekuri, Hajiaghayi, Kortsarz, and Salavatipour~\cite[Theorem~1.1]{CHKS} gave
the first polylogarithmic approximation. They achieved an $O(\log^4 h)$ ratio
for arbitrary demands and both node and edge costs by building junction trees
that route subsets of requests through one vertex. They also gave a separate
greedy edge-only $O(\log^3 h\log\Delta)$-approximation for integer demands
with total demand $\Delta$~\cite[Section~5.2]{CHKS}.

Kortsarz and Nutov~\cite[Theorem~1.3]{KN11} used a stronger junction-tree LP
to obtain an $O(\log^3 n)$-approximation for both node and edge costs when
positive integer demands are polynomially bounded in $n$. More generally, they
achieved $O(\log^2 n\log(n+\Delta))$ in time polynomial in
$n+\Delta$~\cite[Section~2]{KN11}.

These algorithms compare against the integral optimum. Answering an open
question of Chekuri et al.~\cite[Section~6]{CHKS}, Chekuri and
Jain~\cite[Theorem~1]{CJ24} gave a randomized $O(\log D\log^3 n\log
h)$-approximation against the natural LP for edge costs, where $D$ is the
maximum demand when the smallest demand is scaled to $1$. Their algorithm used
demand groups and hop-constrained network design. The tight dependence of the
natural LP integrality gap on $h$ remained open. \Cref{tab:comparison}
summarizes these bounds alongside ours.

\begin{table}[ht!]
\centering
\caption{Approximation guarantees for undirected nonuniform
multicommodity buy-at-bulk. The benchmarks are the integral optimum and the
natural LP optimum.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Work & Approximation factor & Costs & Demands & Benchmark \\
\midrule
Charikar--Karagiozova~\cite{CK05} & $\exp(O(\sqrt{\log h \log\log h})) \log(2D)$ & Edges & Positive integers & Integral \\
Chekuri et al.~\cite{CHKS} & $O(\log^4 h)$ & Nodes and edges & Arbitrary & Integral \\
Chekuri et al.~\cite{CHKS} (greedy) & $O(\log^3 h \log \Delta)$ & Edges & Positive integers & Integral \\
Kortsarz--Nutov~\cite{KN11} & $O(\log^3 n)$ & Nodes and edges & Integers $\le n^{O(1)}$ & Integral \\
Chekuri--Jain~\cite{CJ24} & $O(\log D \log^3 n \log h)$ & Edges & Normalized & Natural LP \\
\midrule
This paper (\Cref{thm:approximation}) & $O(\log h)$ & Nodes and edges & Positive rationals & Natural LP \\
\bottomrule
\end{tabular*}
\end{table}

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Main results}\label{sec:main-results}
We give an algorithm that solves the natural LP and rounds its solution to one
path per request. Its approximation factor depends only on the number of
requests.

\newcommand{\stmtApproximation}{%
Nonuniform buy-at-bulk network design admits a deterministic strongly polynomial
$O(\log h)$-approximation against the natural LP optimum.%
}

\begin{theorem}\label{thm:approximation}
\stmtApproximation
\end{theorem}

More strongly, the rounding bounds each request's length separately, regardless
of how much that request contributes to the total rental cost.

\newcommand{\stmtMainRounding}{%
Every feasible rational LP solution admits deterministic strongly polynomial
rounding with buying cost $O(B\log h)$ and path length $O(D_i\log h)$ for each
request $i$.%
}

\begin{theorem}\label{thm:rounding}
\stmtMainRounding
\end{theorem}

A zero fractional buying cost or length remains zero after rounding.

We next show that the logarithmic LP gap is tight even on edge-only single-sink
instances, and also for the \emph{bidirected rooted cost-distance LP} of Chekuri,
Khanna, and Naor~\cite[Sections~1--2]{CKN01} (\Cref{sec:rooted-lp}), which
replaces each undirected edge by two opposite arcs of identical price and length
supporting directed paths from the root to every source.

\newcommand{\stmtTightGap}{%
For every $h\ge 2$, there is an undirected edge-cost instance with $h$ requests
to a common sink on which both the natural LP and the bidirected rooted
cost-distance LP have integrality gap $\Omega(\log h)$.%
}

\begin{theorem}[Matching edge-only and rooted LP integrality gap]
\label{thm:tight-gap}
\stmtTightGap
\end{theorem}

\Cref{thm:approximation} gives the upper bound for the natural LP, and
\Cref{sec:rooted-lp} transfers it to the bidirected rooted LP.
By \Cref{thm:tight-gap}, both gaps are $\Theta(\log h)$ even on edge-only
single-sink instances. For completeness,
\Cref{sec:node-lower} gives the standard Set Cover reduction for node buying
costs. The reduction yields the elementary node-cost LP gap
(\Cref{thm:node-lower}). By Dinur and Steurer~\cite[Corollary~1.5]{DS14},
\Cref{prop:node-hardness} shows that for every
fixed $\varepsilon\in(0,1)$ no polynomial-time $(1-\varepsilon)\ln h$-approximation
exists unless $\mathsf{P}=\mathsf{NP}$, even with a common sink, unit demands, and
zero vertex and edge lengths.

Because \Cref{thm:rounding} bounds buying cost and every individual path length
simultaneously, \Cref{sec:applications} derives deterministic
$O(\log h)$-approximations for three families of applications.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Prescribed length and hop budgets (\Cref{cor:length-bounds}).}
  Ordinary polynomial-time LP rounding achieves buying cost at most $O(\log h)$
  times the budgeted LP optimum and path lengths at most $O(\log h)$ times each
  budget $d_i$, preserving zero budgets exactly.
  \item \emph{Priority Steiner tree and forest (\Cref{thm:priority}).} A
  strongly polynomial $O(\log h)$-approximation handles node and edge buying
  prices while respecting every deadline exactly, and the natural priority LP has
  a matching $\Theta(\log h)$ gap even for a common root and unit edge prices.
  \item \emph{Menus, cables, and oracle cost functions (\Cref{thm:tariffs}).}
  Deterministic $O(\log h)$-approximations hold for finite affine menus in
  strongly polynomial time, for integer cables via strongly polynomial routing
  arithmetic plus polynomial-time integer division for binary copy counts, and for
  exact-oracle concave or subadditive real-valued cost functions up to the total
  demand (with rational answers at rational loads) using at most $h$ queries per
  resource and strongly polynomial arithmetic excluding oracle evaluation.
\end{itemize}

\subsection{Related work}\label{sec:related}

\paragraph{Nonuniform buy-at-bulk.}
\Cref{tab:comparison} traces the bounds for arbitrary pairs. The first
algorithm groups requests by demand to handle unequal demands
\cite{CK05,Kar07}. The later junction-tree algorithms route groups of requests
through shared roots and compare against the integral optimum~\cite{CHKS,KN11}. Chekuri and Jain~\cite[Theorem~1 and Remark~12]{CJ24}
rounded the natural edge-cost LP, extended the approach to set
connectivity, and asked whether the demand-dependent factor could be removed.
With a common sink, cost-distance already has logarithmic approximations
for edge and node costs~\cite{MPP08,CKN01,CHKS}, and two-cost models also
arise in QoS multicast~\cite{CNS04}. Chekuri, Khanna, and Naor
\cite[Section~1]{CKN01} asked whether their bidirected rooted LP has a
sublogarithmic gap.

\paragraph{Tariffs and routing variants.}
Early work on single-sink edge installation uses discrete cable types
\cite{SCRS97}. General traffic costs can be reduced to affine options under
appropriate input conventions~\cite[Section~2]{CHKS}. In the uniform model,
edge tariffs differ only by a multiplier. Probabilistic metric embeddings
give an $O(\log n)$ multicommodity approximation~\cite{LLR95,AA97,FRT04}.
Constant factors are known for uniform single-sink buy-at-bulk and
multicommodity rent-or-buy~\cite{GMM09,GKPR07}. Protected buy-at-bulk requires disjoint paths. A polylogarithmic
approximation is known for two internally vertex-disjoint paths
\cite{ACSZ11,CJ26}. Related models impose hard
capacities, charge load-dependent energy costs, or place distance
constraints on directed routes~\cite{CCKK15,AIKM20,GKL25}.
\Cref{thm:tariffs} treats finite affine menus, integer cables, and
exact-oracle costs.

\paragraph{Graph tools.}
Congestion decompositions and hop-constrained routing and
embeddings~\cite{Raecke08,HHZ21,GHZ21,Filtser21} underlie earlier LP
rounding~\cite{CJ24}. Related tools include low-stretch trees, clan
embeddings, length-constrained expander decompositions, and low-diameter
tree packing~\cite{AN19,FL21,BHHT26,CPT20}. Center packing was used for
online Steiner forest~\cite{BC97}. Analyses of online greedy give
$O(\log h\log\log h)$ on restricted inputs and a matching worst-case order
in general~\cite{BDM22,GHHJ26}. Sparse and light spanners use
distance and girth arguments~\cite{ADDJS93,AHL02,ADFStW2019}.
Other tools in graph design include high-girth graphs, lifts, cycle bases,
cut sparsification, and its generalizations
\cite{ES63,AL02,CycleSurvey09,BK15,FHHP19}. Submodular minimization, matrix
concentration, minimum-cost flow, and dynamic trees provide algorithmic and
analytic tools for graph problems~\cite{Schrijver00,Tropp12,vdB23,ST83}.
Our proof builds a spanner on trees with shared centers and tracks the
length of each realized path~(\Cref{thm:tree}).

\paragraph{Steiner variants.}
Zero lengths give Steiner forest. For edge costs, there are classical
primal--dual $2$-approximations, a constant-factor greedy algorithm, and
recent guarantees below two~\cite{AKR95,GW95,GK15,AGHJM25,GT26}.
Planar and bounded-treewidth graphs admit approximation
schemes~\cite{BHM11}. Logarithmic guarantees are known for node-weighted
Steiner problems, including tree and forest, and prize-collecting and
unrooted budgeted variants~\cite{KR95,KLLY26,KSS13,BHL13}. The rooted
budgeted case also has bicriteria guarantees~\cite{BHL13}. Our rounding
gives bicriteria length and hop guarantees (\Cref{cor:length-bounds}).
For priority Steiner tree and forest, we preserve eligibility exactly.
The priority LP has a tight logarithmic gap even for a common root and
unit edge prices (\Cref{thm:priority}).

\paragraph{Lower bounds.}
For general concave edge costs, Andrews~\cite{Andrews04} proves
$\Omega(\log^{1/2-\varepsilon} n)$ and $\Omega(\log^{1/4-\varepsilon} n)$
hardness for nonuniform and uniform buy-at-bulk, respectively, for every
fixed $\varepsilon>0$, unless
$\mathsf{NP}\subseteq\mathsf{ZPTIME}(n^{\operatorname{polylog} n})$.
Chuzhoy et al.~\cite[Section~3]{CGNS08} prove $\Omega(\log\log n)$ hardness
for priority Steiner tree and single-sink cost-distance unless
$\mathsf{NP}\subseteq\mathsf{DTIME}(n^{O(\log\log\log n)})$.
Our edge-only LP gap (\Cref{thm:tight-gap}) draws on alternating
attachments~\cite{CGNS08} and Gupta's single paid path
\cite[Section~1.2]{GD08} and gives a tight $\Theta(\log h)$ gap for the
undirected and bidirected rooted LPs. For node buying costs, the standard
Set Cover reduction~\cite{KR95,DS14,Vondrak05} gives a logarithmic LP gap
and rules out a $(1-\varepsilon)\ln h$-approximation for each fixed
$\varepsilon>0$ unless $\mathsf{P}=\mathsf{NP}$, even with a common sink
and zero lengths (\Cref{sec:node-lower}).

\subsection{Technical overview}\label{sec:overview}
We explain the two ideas that keep our upper-bound losses additive rather than
multiplicative and the dyadic charging behind the matching edge-only LP gap.

\paragraph{Packing centers onto abstract paths.}
After moving edge costs to vertices and isolating terminals as free leaves
(\Cref{lem:node-reduction}), each request retains the shortest half of its
fractional flow. Across logarithmically many geometrically spaced buying levels,
we route very cheap requests directly and mark vertices reachable from each
remaining endpoint within each level's buying threshold. Scanning endpoint rows in
nondecreasing order of retained length creates a new center whenever overlap with
earlier centers has small fractional opening, and otherwise saves the overlap for
a single global greedy weighted set cover $S$. Disjoint fresh marks bound center
prices at each level by $O(B)$, and paying for $S$ once lets every endpoint reach
an earlier center through a low-price, low-length residual \emph{arm}. Listing a
request's assigned centers up to its top level and back down yields an abstract
path $T_i$ (\Cref{fig:overview}) whose pairwise links in $G$ cost at most the
maximum path-edge price between them and stay within a constant multiple of the
request's length scale plus endpoint allowances.

\begin{figure}[ht!]
\centering
\begin{tikzpicture}[x=1.28cm,y=.88cm,line cap=round,
  every node/.style={font=\small},
  term/.style={circle,inner sep=2pt,fill=black},
  ctr/.style={circle,draw=black,fill=white,thick,inner sep=2.2pt}]
  \node[term,label=below:$s_i$] (s) at (0,0) {};
  \node[term,label=below:$t_i$] (t) at (8,0) {};
  \foreach \x/\lbl/\a/\b in {0/0/a/f,1.2/1/b/e,3.1/k/c/d}{
    \node[ctr,label=above:{$c_{\lbl}(s_i)$}] (\a) at (\x,1.8) {};
    \node[ctr,label=above:{$c_{\lbl}(t_i)$}] (\b) at (8-\x,1.8) {};
    \draw[Gray,dashed] (s)--(\a) (t)--(\b);
  }
  \draw[MidnightBlue,thick] (a)--(b) (c)--(d) (e)--(f);
  \draw[MidnightBlue,thick,dashed] (b)--(c) (d)--(e);
  \draw[ForestGreen,very thick] (b)--(s)--(t)--(f);
  \node[below,ForestGreen] at (4,0) {$Q_i$};
  \node[below,MidnightBlue] at (4,1.8) {weight $10\tau_k$};
  \draw[ForestGreen,thick,>=Stealth,<->] (1.2,2.68) to[bend left=15]
    node[above]{one available link} (8,2.68);
\end{tikzpicture}
\caption{The geometric center path $T_i$ for a non-direct request $(s_i,t_i)$ with
top level $k=k_i$. Dashed segments represent residual arms connecting endpoints to
assigned centers. The highlighted route realizes one available link across the
middle edge using two arms and the cheapest retained path $Q_i$. A link with both
endpoints on the same side uses only two arms to the same terminal.}
\label{fig:overview}
\end{figure}

\paragraph{Cluster potential across length scales.}
Routing each level of $T_i$ separately would multiply a logarithmic stretch by the
number of levels. Instead, we round positive request lengths onto a spaced
geometric grid and build one spanner (\Cref{thm:tree}) for all abstract paths at
once, sweeping length buckets from shortest to longest. Entering bucket $W$,
previously merged clusters have augmented diameter below the scale of $W$. Keeping
that partition frozen during bucket $W$, we define a cluster's \emph{activity} as
the highest price at which some path in bucket $W$ crosses between the cluster and
the outside. Linking occurrences to their closest heavier ancestor yields
affordable candidates attaining every cluster's activity. Having each active
cluster pick its heaviest incident candidate forms a forest, which bipartitions
into vertex-disjoint stars capturing at least half of the bucket's activity.
Merging each star drops the global cluster potential---the sum over clusters of
maximum point prices---by at least its leaves' activities while keeping new
cluster diameters below the next bucket's scale. Because the potential starts at
the total center price $P$ and stays nonnegative, activities across all length
scales telescope to $O(P)$ instead of multiplying by the number of scales.

\paragraph{Packet mass across layers inside a ball.}
Inside one bucket, projecting active paths to cliques and growing a breadth-first
ball until the next layer at most doubles its activity yields logarithmic radius
$D$ while keeping routing cost linear in the bucket's activity. Routing a ball
layer by layer would multiply $D$ by a logarithmic stretch per layer. Instead, we
place one unit of mass at every cluster and sweep layers inward from $D$ to the
root, buying one link per nonroot cluster and never splitting packets across layer
boundaries. Exceptional clusters exit directly to the previous layer, while
ordinary clusters follow rising-activity plans along which a single direct link
from an earlier origin to the next stop is affordable for the cluster being
processed. Processing ordinary clusters in increasing activity order ensures all
arrivals precede processing. When packets meet, we either restart the origin at
the meeting cluster (if total mass at least doubles the winner's mass) or keep the
winner's origin (letting losing units switch through the meeting cluster via at
most two already bought hops). Every origin change at least doubles a unit's
packet mass, and masses never decrease across layer boundaries, so every unit
incurs only a logarithmic number of origin-change hops across all $D$ layers
combined plus at most two links to exit each layer. The two hop counts therefore
add instead of multiplying.

\paragraph{Dyadic witness charging for the edge-only gap.}
In \Cref{sec:tight-lower}, all paid edges form a single path, while free
connectors of rapidly growing lengths attach sources and a common root across
logarithmically many levels that double the block count. Splitting each source
across $p$ disjoint half-cell routes keeps total fractional buying to $O(1/p)$ of
the paid path with negligible rental in the undirected and bidirected rooted LPs.
Integrally, demands give each source a weight---summing across levels to
$\Omega(\log h)$ times that fractional buying cost---so each source must pay its
weight in rental on a higher-level connector or, by attachment parity, buy an
aligned dyadic half-cell witness. Inclusion-maximal witnesses are edge-disjoint:
for one of buying price $L$, levels whose blocks contain the witness contribute a
geometric sum $O(L)$, and levels with blocks tiled inside the witness contribute
at most $L/(2p)$ each. Taking $p$ above the number of levels yields an
$\Omega(\log h)$ gap.

\paragraph{Organization.}
\Cref{sec:prelim} sets up the model, edge-to-node reduction, and strongly
polynomial compact LP. \Cref{sec:upper-bound} proves
\Cref{thm:approximation,thm:rounding} and the spanner result (\Cref{thm:tree}).
\Cref{sec:tight-lower} proves the edge-only and rooted LP gap
(\Cref{thm:tight-gap}), \Cref{sec:applications} proves the applications
(\Cref{cor:length-bounds,thm:priority,thm:tariffs}), and \Cref{sec:node-lower}
collects the node-cost Set Cover lower bounds.

\section{Model and linear relaxation}\label{sec:prelim}
We are given an undirected graph $G=(V,E)$ and $h$ requests $(s_i,t_i)$ for
$i\in[h]:=\{1,\dots,h\}$, where each request $i$ has a positive rational demand
$\delta_i>0$. A \emph{resource} is a vertex $v\in V$ or an edge $e\in E$. Each
resource $r\in V\cup E$ has a nonnegative rational \emph{buying price} $b_r\ge 0$
and a nonnegative rational \emph{rental length} $\ell_r\ge 0$, with zero values on
unweighted resources. All numerical inputs are rationals encoded in binary.

For a resource set $F\subseteq V\cup E$ (or a subgraph $F=(V(F),E(F))$), we write
$b(F):=\sum_{r\in F} b_r$ for its total buying price. For a walk
$W=(v_0,e_1,v_1,\dots,e_k,v_k)$ in $G$, its \emph{length} $\ell(W)$ sums resource
lengths with multiplicity,
\begin{equation*}
  \ell(W) := \sum_{t=0}^k \ell_{v_t} + \sum_{t=1}^k \ell_{e_t},
\end{equation*}
while its \emph{buying price} $b(W)$ counts each distinct visited vertex and edge
once, meaning $b(W):=b(V(W)\cup E(W))$. For a simple path $P$, both definitions
agree with summing $\ell_r$ and $b_r$ over all vertices (including both endpoints)
and edges of $P$. Because prices and lengths are nonnegative, concatenating two
walks $W_1$ and $W_2$ at a shared endpoint $v$ gives a walk $W$ with
$\ell(W)=\ell(W_1)+\ell(W_2)-\ell_v\le \ell(W_1)+\ell(W_2)$ and
$b(W)\le b(W_1)+b(W_2)$. Likewise, deleting cycles from an $s_i$--$t_i$ walk $W$
produces a simple $s_i$--$t_i$ path $P$ in the same subgraph with
$\ell(P)\le\ell(W)$.

An integral solution selects one simple $s_i$--$t_i$ path $P_i$ for each $i\in[h]$
and pays
\begin{equation*}
  b\Bigl(\bigcup_{i=1}^h P_i\Bigr) + \sum_{i=1}^h \delta_i \ell(P_i).
\end{equation*}
Buying a resource pays its upfront price once and never removes its rental length.
We denote the minimum integral cost by $\OPT$.

If $h=0$, the empty routing has cost zero. Graph traversal checks upfront that
every pair $(s_i,t_i)$ is connected in $G$. Throughout the rest of the paper we
assume $h\ge 1$ and that every request is connected. All unqualified logarithms
are base $2$, and $\ln$ denotes the natural logarithm. Asymptotic bounds in
$\log h$ follow the standard convention $h\ge 2$, while our internal rounding
proofs use the positive integer
\begin{equation*}
  H := \lceil \log(2h) \rceil,
\end{equation*}
which satisfies $H\ge 1$, $2^H\ge 2h$, and $H=O(\log h)$.

\subsection{The natural affine LP}
We define the natural path-based multicommodity flow relaxation on $G=(V,E)$.

\begin{definition}[Natural affine LP]\label{def:natural-lp}
For each request $i\in[h]$, let $\mathcal P_i$ be the set of simple $s_i$--$t_i$
paths in $G$. The \emph{natural affine LP} assigns an opening variable
$x_a\in[0,1]$ to each resource $a\in V\cup E$ and a flow variable $f_{iP}\ge 0$
to each $i\in[h]$ and $P\in\mathcal P_i$, subject to
\begin{align}
  \sum_{P\in\mathcal P_i} f_{iP} &= 1 &&\text{for all } i\in[h], \notag\\
  f_i(a) := \sum_{P\in\mathcal P_i:\, a\in P} f_{iP} &\le x_a
    &&\text{for all } i\in[h] \text{ and } a\in V\cup E, \label{eq:lp}\\
  0 \le x_a \le 1,\quad f_{iP} &\ge 0
    &&\text{for all } i\in[h],\, a\in V\cup E,\, \text{and } P\in\mathcal P_i. \notag
\end{align}
For a feasible solution $(x,f)$, define its \emph{fractional buying cost} $B$, the
\emph{fractional length} $D_i$ of request $i$, and its \emph{fractional rental
cost} $R$ by
\begin{equation*}
  B := \sum_{a\in V\cup E} b_a x_a,\qquad
  D_i := \sum_{P\in\mathcal P_i} \ell(P) f_{iP} = \sum_{a\in V\cup E} \ell_a f_i(a),\qquad
  R := \sum_{i=1}^h \delta_i D_i.
\end{equation*}
The LP minimizes $B+R$, and we denote its optimal value by $\LP$. We write
$\mathcal P_i^+ := \{P\in\mathcal P_i : f_{iP}>0\}$, and call the union of all
vertices and edges traversed by paths in $\bigcup_{i=1}^h \mathcal P_i^+$ the
\emph{positive-flow support} of $(x,f)$.
\end{definition}

Restricting $x_a,f_{iP}\in\{0,1\}$ in \Cref{def:natural-lp} recovers the integral
problem, so $\LP\le\OPT$. Sharing is captured by imposing $f_i(a)\le x_a$
separately per commodity $i$ rather than summing $f_i(a)$ across commodities.

\subsection{Reduction to node costs and distinct terminal leaves}
Following the standard edge-subdivision transformation~\cite[Section~1]{KR95},
\cite[Section~2]{CHKS}, we move all edge prices and lengths onto vertices and
isolate each terminal occurrence. Call an instance (or graph) \emph{node-cost} if
$b_e=\ell_e=0$ for every edge $e$, and call a request endpoint $z\in\{s_i,t_i\}$
a \emph{private terminal leaf} if it is a degree-one vertex with $b_z=\ell_z=0$
that coincides with no other endpoint among $s_1,t_1,\dots,s_h,t_h$.

\begin{lemma}[Edge-to-node reduction]\label{lem:node-reduction}
Any undirected nonuniform buy-at-bulk instance with node and edge costs can be
transformed in strongly polynomial time into an equivalent node-cost instance on a
graph $G'=(V',E')$ with the same $h$ demands and $2h$ private terminal leaves. The
transformation preserves the integral objective and the natural affine LP
relaxation (\Cref{def:natural-lp}), including fractional buying cost, every
individual request's fractional length, and the positive-flow support.
\end{lemma}
\begin{proof}
Construct $G'=(V',E')$ from $G=(V,E)$ in two steps. First, subdivide every edge
$e\in E$ by inserting a degree-two vertex $v_e$ with $b_{v_e}=b_e$ and
$\ell_{v_e}=\ell_e$, and set $b_{e'}=\ell_{e'}=0$ for all edges $e'\in E'$.
Second, for each $i\in[h]$, attach two fresh degree-one leaves $s'_i$ adjacent to
$s_i$ and $t'_i$ adjacent to $t_i$, each of buying price $0$ and length $0$, and
replace $(s_i,t_i)$ by $(s'_i,t'_i)$. Then $s'_1,t'_1,\dots,s'_h,t'_h$ are $2h$
private terminal leaves, $|V'|=|V|+|E|+2h$, $|E'|=2|E|+2h$, and no arithmetic on
numerical inputs is performed.

Map each simple $s_i$--$t_i$ path $P$ in $G$ (possibly a single vertex when
$s_i=t_i$) to the simple $s'_i$--$t'_i$ path $P'$ in $G'$ obtained by replacing
each edge $e\in P$ by its subdivision vertex $v_e$ and attaching $s'_i$ and $t'_i$
at the two ends. Conversely, because private terminal leaves have degree one, a
simple $s'_i$--$t'_i$ path $P'$ in $G'$ cannot visit any other private terminal
leaf. It begins with $(s'_i,s_i)$, ends with $(t_i,t'_i)$, and passes through any
subdivision vertex $v_e$ between the two endpoints of $e$. Stripping $s'_i$ and
$t'_i$ and suppressing each $v_e$ back to $e$ recovers a simple $s_i$--$t_i$ path
$P$ in $G$. These inverse maps preserve the buying price of every path union and
the length of every individual path.

For the LP relaxation (\Cref{def:natural-lp}), extend any feasible solution
$(x,f)$ on $G$ to $G'$ by setting $x_{v_e}=x_e$ for $e\in E$,
$x_{s'_i}=x_{t'_i}=1$ for $i\in[h]$, $x_{e'}=1$ for $e'\in E'$, and transferring
each weight $f_{iP}$ to $P'$. Conversely, project any feasible solution $(x',f')$
on $G'$ back to $G$ by setting $x_v=x'_v$ for $v\in V$, $x_e=x'_{v_e}$ for
$e\in E$, and transferring each weight $f'_{iP'}$ to $P$. Both maps preserve
feasibility, every vertex and edge throughput, the fractional buying cost, every
per-request fractional length, and the positive-flow support (if $P'$ uses only
vertices and edges lying on positive-flow paths of $(x',f')$, then every vertex
$v\in P$ and every edge $e\in P$—via $v_e\in P'$—lies on a projected positive-flow
path of $(x,f)$).
\end{proof}

By \Cref{lem:node-reduction}, for compact optimization and rounding we work on a
node-cost graph $G=(V,E)$ whose $2h$ terminals $s_1,t_1,\dots,s_h,t_h$ are
private terminal leaves. In particular, $s_i\neq t_i$ for every $i\in[h]$, and
since $b_e=\ell_e=0$ for every edge $e\in E$, edge opening variables in
\Cref{def:natural-lp} carry zero cost and can be fixed to $x_e=1$.

\subsection{Compact arc-flow LP and strongly polynomial optimization}
After \Cref{lem:node-reduction}, we define the \emph{compact arc-flow LP} on the
node-cost graph $G=(V,E)$ with private terminal leaves by replacing each edge
$uv\in E$ with two opposite directed arcs $(u,v)$ and $(v,u)$. Introduce an
opening variable $x_v\ge 0$ on every $v\in V$, and for each $i\in[h]$, an arc
flow $g_i(u,v)\ge 0$ on every directed arc $(u,v)$ and a vertex throughput
$y_i(v)\ge 0$ on every $v\in V$. Impose for all $i\in[h]$ and $v\in V$
\begin{align*}
  y_i(v) - \sum_{u:\, uv\in E} g_i(u,v) &= \mathbf 1_{\{v=s_i\}}, &
  y_i(v) - \sum_{u:\, uv\in E} g_i(v,u) &= \mathbf 1_{\{v=t_i\}},\\
  y_i(v) - x_v &\le 0, &
  x_v &\le 1,
\end{align*}
with all variables nonnegative, minimizing
$\sum_{v\in V} b_v x_v + \sum_{i=1}^h \delta_i \sum_{v\in V} \ell_v y_i(v)$. The
first two equalities enforce flow conservation and equate $y_i(v)$ with the flow
entering $v$ (plus one unit injected at $s_i$) and leaving $v$ (plus one unit
absorbed at $t_i$). For a feasible solution $(x,g,y)$, the fractional buying cost
is $B=\sum_{v\in V} b_v x_v$, request $i$'s fractional length is
$D_i=\sum_{v\in V} \ell_v y_i(v)$, and the positive-flow support consists of all
vertices $v$ with $y_i(v)>0$ and edges $uv\in E$ with $g_i(u,v)+g_i(v,u)>0$ for
some $i\in[h]$.

\begin{lemma}[Compact LP and strongly polynomial flow decomposition]
\label{lem:lp-solution}
After \Cref{lem:node-reduction}, the compact arc-flow LP is equivalent to the
natural affine LP (\Cref{def:natural-lp}), and an optimal rational solution to it
can be computed in deterministic strongly polynomial time. Moreover, given any
feasible rational compact solution $(x,g,y)$, a deterministic strongly polynomial
procedure produces explicit positive-flow lists $\mathcal P_i^+$ of at most
$2|E|$ simple $s_i$--$t_i$ paths per commodity satisfying \eqref{eq:lp} without
increasing $B$, any $D_i$, or the positive-flow support.
\end{lemma}
\begin{proof}
Adding nonnegative slacks puts the compact arc-flow LP into standard form with
$O(|V|+h(|V|+|E|))$ variables and constraints, constraint matrix entries in
$\{0,1,-1\}$, right-hand sides in $\{0,1\}$, and all prices, lengths, and demands
confined to the objective. By Tardos's algorithm~\cite{Tar86}, an optimal rational
solution $(x,g,y)$ can be computed in deterministic strongly polynomial time, with
arithmetic operations polynomial in $h$, $|V|$, and $|E|$ and intermediate bit
lengths polynomial in the instance encoding length.

To prove equivalence, any feasible path solution $(x,f)$ of \eqref{eq:lp} induces
a feasible compact solution of the same cost by restricting $x$ to $V$, orienting
each $P\in\mathcal P_i^+$ from $s_i$ to $t_i$, setting $g_i(u,v)$ to the total
weight of paths traversing $(u,v)$, and setting $y_i(v)=f_i(v)$.

Conversely, let $(x,g,y)$ be any feasible rational compact solution and fix
$i\in[h]$. Because $y_i(s_i)=1+\sum_u g_i(u,s_i)\le x_{s_i}\le 1$ and arc flows
are nonnegative, no positive flow enters $s_i$. Similarly, $y_i(t_i)\le 1$ implies
no positive flow leaves $t_i$. Subtracting the first two equalities of the
compact arc-flow LP shows that $g_i$ has net outflow $1$ at $s_i$, net inflow $1$
at $t_i$, and net outflow $0$ elsewhere. Following standard flow
decomposition~\cite[Theorem~3.5]{AMO93}, initialize residual arc flows to $g_i$
and residual supply $r:=1$ at $s_i$. While $r>0$, walk from $s_i$ along arbitrary
positive residual outgoing arcs. Every visited vertex outside $\{s_i,t_i\}$ has
positive residual inflow and hence positive residual outflow, so within at most
$|V|$ steps the walk either reaches $t_i$ (yielding a simple directed
$s_i$--$t_i$ path $P$) or repeats a vertex (yielding a simple directed cycle $C$).
Let $\alpha>0$ be the minimum residual flow on $P$ or $C$, and subtract $\alpha$
from its arcs. In the path case, $\alpha\le r$ because $\alpha$ is at most the
flow on the first arc leaving $s_i$, so we reduce $r$ by $\alpha$ and record the
undirected simple path $P$ with weight $f_{iP}=\alpha$. In the cycle case,
$s_i\notin C$ because no arc enters $s_i$, so $r$ is unchanged and $C$ is
discarded. Each iteration zeros at least one of the $2|E|$ directed arcs, so the
loop finishes in at most $2|E|$ iterations with $r=0$ and any remaining
circulation is discarded.

The extracted simple paths have total weight $1$, and every vertex and edge they
use had positive throughput or arc flow in $(x,g,y)$, so the positive-flow support
does not increase. Discarded cycles and remaining circulation contribute
nonnegatively to $y_i(v)$, so $f_i(v)\le y_i(v)\le x_v$ for all $v\in V$. Setting
$x_e=1$ for every $e\in E$ (where $b_e=\ell_e=0$) also gives $f_i(e)\le 1=x_e$,
establishing feasibility in \eqref{eq:lp}. Because $\ell_v\ge 0$ and
$b_e=\ell_e=0$ for all $e\in E$, we get
$\sum_{v\in V} \ell_v f_i(v)\le \sum_{v\in V} \ell_v y_i(v)$, so $D_i$ and $R$ do
not increase while $B$ is unchanged. Hence both formulations are equivalent and
share the optimal value $\LP$.

Each iteration finds a minimum and updates residual flows on at most $|V|$ arcs,
so across all $h$ commodities the decomposition uses $O(h|V||E|)$ arithmetic
operations (polynomial in $h$, $|V|$, and $|E|$). For bit lengths during
commodity $i$'s decomposition, let $M_i$ be the product of the denominators of all
positive input arc flows $g_i(u,v)$. The bit length of $M_i$ is at most the sum of
the input denominator bit lengths. Every input arc flow is an integer multiple of
$1/M_i$ in $[0,1]$, and minimum selection and subtraction preserve this invariant.
Every residual flow and extracted path weight $f_{iP}$ therefore stays a multiple
of $1/M_i$ in $[0,1]$, keeping all bit lengths polynomial in the input encoding
length.
\end{proof}

When explicit positive-flow simple path lists $\mathcal P_i^+$ are given, we use
them directly. When a compact arc-flow solution is given or computed via
\Cref{lem:lp-solution}, we first decompose it into lists $\mathcal P_i^+$ of at
most $2|E|$ simple paths per commodity without increasing $B$, any $D_i$, or the
positive-flow support.

\Needspace{8\baselineskip}
\section{Deterministic strongly polynomial rounding}\label{sec:upper-bound}
The approximation algorithm combines the compact LP with a rounding step.

\begin{reptheorem}{thm:approximation}
\stmtApproximation
\end{reptheorem}

\begin{proof}[Proof of \Cref{thm:approximation}]
By \Cref{lem:lp-solution}, we can find an optimal rational solution to the
natural LP in deterministic strongly polynomial time. Its buying cost $B$
and lengths $D_i$ satisfy $B+\sum_{i=1}^h \delta_i D_i=\LP$.
Apply \Cref{thm:rounding}, proved below, to this solution. It bounds the
buying cost by $O(\log h)B$ and each path length by $O(\log h)D_i$.
Weighting each length by $\delta_i$ and adding the buying cost gives total
cost at most $O(\log h)\LP$. Both steps take deterministic strongly
polynomial time.
\end{proof}

\begin{reptheorem}{thm:rounding}
\stmtMainRounding
\end{reptheorem}

In fact, the proof returns simple $s_i$--$t_i$ paths $P_1,\dots,P_h$ in the
positive-flow support of the given LP solution.

By \Cref{lem:node-reduction}, we work on a node-cost graph $G=(V,E)$ whose $2h$
terminals $s_1,t_1,\dots,s_h,t_h$ are private terminal leaves. We are given
$h\ge 1$ and a feasible rational solution $(x,f)$ to \Cref{def:natural-lp} via
positive-flow simple path lists $\mathcal P_i^+$ for each $i\in[h]$, obtained
from a compact arc-flow solution by \Cref{lem:lp-solution} when needed. Recall
from \Cref{sec:prelim} that $H=\lceil\log(2h)\rceil\ge 1$, and that in this
node-cost graph the length $\ell(W)$ of a walk $W$ sums $\ell_v$ over its
vertices with multiplicity while its buying price $b(W)$ counts each distinct
vertex of $W$ once.

The rounding has two stages. First, we pack centers at $O(\log h)$ geometrically
spaced buying levels and buy one greedy set cover so that every non-direct request
induces an abstract path of centers with bounded residual arm costs. Second, we
round the per-request length thresholds onto a local geometric grid of ratio $8$
and build one spanner for the entire family of abstract paths, keeping both buying
cost and every path length within $O(\log h)$ times their fractional values.

We handle zero fractional buying cost first.

\begin{lemma}[Zero buying budget]\label{lem:zero-buy}
If $B=0$, choosing a shortest path $P_i\in\mathcal P_i^+$ for each $i\in[h]$ gives
simple paths in the positive-flow support of $(x,f)$ with
$b(\bigcup_{i=1}^h P_i)=0$ and $\ell(P_i)\le D_i$ for all $i\in[h]$.
\end{lemma}
\begin{proof}
Every $P_i\in\mathcal P_i^+$ lies in the positive-flow support of $(x,f)$ by
definition. Because $b_v\ge 0$ and $x_v\ge f_i(v)\ge 0$, the equality
$B=\sum_{v\in V} b_v x_v=0$ forces $b_v=0$ whenever $x_v>0$. Every vertex
$v\in P_i$ has $x_v\ge f_i(v)\ge f_{iP_i}>0$, so $b_v=0$ and
$b(\bigcup_{i=1}^h P_i)=0$. Minimality of $\ell(P_i)$ over $\mathcal P_i^+$ gives
$\ell(P_i)\le \sum_{P\in\mathcal P_i^+} f_{iP}\ell(P)=D_i$.
\end{proof}

Assume $B>0$ for the rest of \Cref{sec:upper-bound}.

\subsection{Retained paths, buying levels, and marked prefixes}\label{sec:packing}
To control each request's length directly against $D_i$ without touching demands,
we discard the longest half of each request's flow and build all connections from
prefixes of the retained half.

For each $i\in[h]$, sort $\mathcal P_i^+$ in nondecreasing order of $\ell(P)$ and
define the median length threshold
\begin{equation*}
  U_i := \min\left\{\ell(P) : P\in\mathcal P_i^+,\
    \sum_{P'\in\mathcal P_i^+:\,\ell(P')\le \ell(P)} f_{iP'} \ge \frac{1}{2}
  \right\}.
\end{equation*}
Let $\mathcal R_i := \{P\in\mathcal P_i^+ : \ell(P)\le U_i\}$ be the set of
\emph{retained paths} for request $i$, and let $Q_i\in\mathcal R_i$ minimize
$b(Q_i)$, breaking ties by input order.

\begin{lemma}[Retained paths and cheapest witness]\label{lem:retained}
For every $i\in[h]$, the set $\mathcal R_i$ carries total flow at least $1/2$, its
threshold satisfies $U_i\le 2D_i$, and its cheapest path satisfies $b(Q_i)\le 2B$
and $\ell(Q_i)\le U_i$. In particular, $D_i=0$ implies $U_i=0$ and $\ell(P)=0$ for
every $P\in\mathcal R_i$.
\end{lemma}
\begin{proof}
Total flow at least $1/2$ holds by definition of $U_i$. If $U_i>0$, then
minimality of $U_i$ implies that paths in $\mathcal P_i^+$ of length strictly less
than $U_i$ carry total flow strictly less than $1/2$, so paths of length at least
$U_i$ carry total flow strictly greater than $1/2$. Therefore
\begin{equation*}
  D_i = \sum_{P\in\mathcal P_i^+} f_{iP}\ell(P)
  \ge U_i \sum_{P\in\mathcal P_i^+:\,\ell(P)\ge U_i} f_{iP}
  > \frac{1}{2} U_i,
\end{equation*}
giving $U_i<2D_i$ (and $U_i\le 2D_i$ also holds when $U_i=0$). If $D_i=0$, this
forces $U_i=0$, so every $P\in\mathcal R_i$ has $\ell(P)=0$.

For $b(Q_i)$, since $b(P)\ge b(Q_i)$ for every $P\in\mathcal R_i$ and
$\mathcal R_i$ carries flow at least $1/2$, applying \eqref{eq:lp} yields
\begin{equation*}
  \frac{1}{2} b(Q_i)
  \le \sum_{P\in\mathcal R_i} f_{iP} b(P)
  \le \sum_{P\in\mathcal P_i^+} f_{iP} \sum_{v\in P} b_v
  = \sum_{v\in V} b_v f_i(v)
  \le \sum_{v\in V} b_v x_v = B.
\end{equation*}
Hence $b(Q_i)\le 2B$, and $\ell(Q_i)\le U_i$ because $Q_i\in\mathcal R_i$.
\end{proof}

Set geometrically spaced buying thresholds with ratio $4$ by defining
\begin{equation*}
  J := \lceil H/2 \rceil, \qquad
  \tau_j := 4^j \frac{B}{h} \quad (0\le j\le J).
\end{equation*}
Because $H\ge 1$, we have $1\le J\le H$ and $4^J=2^{2J}\ge 2^H\ge 2h$, so
$\tau_J=4^J B/h\ge 2B\ge b(Q_i)$ for all $i\in[h]$ by \Cref{lem:retained}.

Call request $i$ \emph{direct} if $b(Q_i)\le\tau_0$ and \emph{non-direct}
otherwise. For every non-direct request $i$, define its top active level
\begin{equation*}
  k_i := \max\{j\in\{0,\dots,J-1\} : \tau_j < b(Q_i)\}.
\end{equation*}
Since $\tau_0 < b(Q_i) \le \tau_J$, we have $0\le k_i\le J-1$ and
\begin{equation}\label{eq:top-level}
  \tau_{k_i} < b(Q_i) \le \tau_{k_i+1} = 4\tau_{k_i}.
\end{equation}

For each non-direct request $i$, each endpoint $z\in\{s_i,t_i\}$, and each level
$j\in\{0,\dots,k_i\}$, form a \emph{row} $r=(i,z,j)$. Because $k_i+1\le J$, there
are at most $2hJ$ rows in total. Reading every retained path $P\in\mathcal R_i$
from $z$, define the \emph{mark set} $M_r\subseteq V$ by
\begin{equation*}
  M_r := \left\{v\in V : \text{there exists } P\in\mathcal R_i \text{ containing }
  v \text{ with } \sum_{u\text{ strictly before }v\text{ on }P} b_u < \tau_j
  \right\}.
\end{equation*}
For each $v\in M_r$, store one witnessing prefix $W_{r,v}$ from $z$ through $v$ on
such a path $P\in\mathcal R_i$. Every vertex and edge of $W_{r,v}$ belongs to a
path in $\mathcal R_i\subseteq\mathcal P_i^+$ and thus lies in the positive-flow
support of $(x,f)$. Moreover, $\ell(W_{r,v})\le U_i$, and the vertices strictly
preceding $v$ on $W_{r,v}$ have buying prices summing to strictly less than
$\tau_j$.

For any row $r=(i,z,j)$ and any $P\in\mathcal R_i$, we have
$b(P)\ge b(Q_i)>\tau_j$ since $j\le k_i$. Reading $P$ from $z$, let $v^*$ be the
first vertex whose prefix from $z$ through $v^*$ has buying price at least
$\tau_j$. Every vertex on that prefix, including $v^*$, has strict-prefix buying
price strictly less than $\tau_j$, so the entire prefix lies in $M_r$. Thus
\begin{equation}\label{eq:mark-spend}
  \sum_{v\in P\cap M_r} b_v \ge \tau_j
  \qquad\text{for every row } r=(i,z,j) \text{ and every } P\in\mathcal R_i.
\end{equation}
Excluding $b_{v^*}$ from the marking test allows a single high-price vertex $v^*$
to be paid once by a common set cover whenever two prefixes meet there.

\subsection{Center packing, overlap set cover, and residual arms}
\label{sec:cover-arms}
We select all centers across all levels using the original buying prices before
purchasing any vertices. At each level $j\in\{0,\dots,J-1\}$ independently,
process all level-$j$ rows $r=(i,z,j)$ in nondecreasing order of $U_i$, breaking
ties by request index and then $s_i$ before $t_i$. Maintain a set $M\subseteq V$,
initially empty, equal to the union of mark sets of all centers created so far at
level $j$. When processing $r=(i,z,j)$, form the overlap $A_r := M_r\cap M$.
\begin{itemize}
  \item If $\sum_{v\in A_r} x_v < 1/4$, create a new \emph{center} $c=(z,j)$ at
  level $j$ with representative vertex $z$ and length allowance $u(c):=U_i$, set
  $c_j(z):=c$, and update $M\gets M\cup M_r$. For each newly added vertex
  $v\in M_r\setminus A_r$, record $c$ as the earlier center marking $v$ at level
  $j$, together with its witness prefix $W_{r,v}$.
  \item If $\sum_{v\in A_r} x_v \ge 1/4$, freeze $A_r$ and place it into a global
  covering family $\mathcal A$. Every vertex $v\in A_r$ already belongs to $M$ and
  hence already has a recorded earlier center at level $j$.
\end{itemize}
Centers at different levels are distinct abstract points even when they share a
representative leaf $z$. For each level $j\in\{0,\dots,J-1\}$, let $N_j$ be the
number of centers created at level $j$. Let $N:=\sum_{j=0}^{J-1} N_j$ be the
total number of centers and $P:=\sum_{j=0}^{J-1} 10\tau_j N_j$ be their total
price.

\begin{lemma}[Center packing]\label{lem:centers}
For every level $j\in\{0,\dots,J-1\}$, we have $N_j\tau_j \le 4B$. Consequently,
\begin{equation}\label{eq:N-and-P}
  N < 6h \qquad\text{and}\qquad P \le 40JB \le 40HB.
\end{equation}
\end{lemma}
\begin{proof}
Fix a level $j$, and consider any row $r=(i,z,j)$ that creates a center at level
$j$, with overlap $A_r=M_r\cap M$ at creation time. By \eqref{eq:lp} and the
creation rule, the retained paths of request $i$ meeting $A_r$ carry total flow
\begin{equation*}
  \sum_{P\in\mathcal R_i:\, P\cap A_r\neq\varnothing} f_{iP}
  \le \sum_{v\in A_r} \sum_{P\in\mathcal R_i:\, v\in P} f_{iP}
  \le \sum_{v\in A_r} f_i(v)
  \le \sum_{v\in A_r} x_v < \frac{1}{4}.
\end{equation*}
By \Cref{lem:retained}, $\mathcal R_i$ carries total flow at least $1/2$, so
$\mathcal R_i^{\mathrm{fresh}} := \{P\in\mathcal R_i : P\cap A_r=\varnothing\}$
carries total flow strictly greater than $1/4$. Every path
$P\in\mathcal R_i^{\mathrm{fresh}}$ satisfies
$P\cap M_r\subseteq M_r\setminus A_r$ and therefore
$\sum_{v\in P\cap(M_r\setminus A_r)} b_v\ge\tau_j$ by \eqref{eq:mark-spend}.
Weighting by $f_{iP}$ and using \eqref{eq:lp} gives
\begin{equation*}
  \frac{1}{4}\tau_j
  < \sum_{P\in\mathcal R_i^{\mathrm{fresh}}} f_{iP}
    \sum_{v\in P\cap(M_r\setminus A_r)} b_v
  \le \sum_{v\in M_r\setminus A_r} b_v f_i(v)
  \le \sum_{v\in M_r\setminus A_r} b_v x_v.
\end{equation*}
Because each created center adds all of $M_r$ to $M$, the fresh sets
$M_r\setminus A_r$ of the $N_j$ centers at level $j$ are pairwise disjoint subsets
of $V$. Summing over all $N_j$ centers yields
$\frac{1}{4}N_j\tau_j\le \sum_{v\in V} b_v x_v = B$, so $N_j\tau_j\le 4B$.

For \eqref{eq:N-and-P}, summing $10\tau_j N_j\le 40B$ over $0\le j\le J-1$ and
using $J\le H$ gives $P\le 40JB\le 40HB$. Dividing $N_j\tau_j\le 4B$ by
$\tau_j=4^j B/h$ gives
\begin{equation*}
  N = \sum_{j=0}^{J-1} N_j
  \le 4h \sum_{j=0}^{J-1} 4^{-j}
  < 4h\cdot\frac{4}{3} < 6h. \qedhere
\end{equation*}
\end{proof}

Next, cover all frozen sets in $\mathcal A$ together using greedy weighted set
cover. Let $d_v$ be the number of currently uncovered sets in $\mathcal A$
containing $v\in V$. While some set in $\mathcal A$ remains uncovered, pick
$v\in V$ with $d_v>0$ minimizing $b_v/d_v$ (breaking ties by vertex index) and add
$v$ to a bought vertex set $S$. Every $A_r\in\mathcal A$ satisfies
$\sum_{v\in A_r} x_v\ge 1/4 > 0$ and is therefore nonempty, so the loop terminates
in at most $|V|$ steps with a cover $S$ of $\mathcal A$.

\begin{lemma}[Greedy overlap set cover]\label{lem:cover}
Every vertex of $S$ lies in the positive-flow support of $(x,f)$, and
$b(S) \le 12 H B$.
\end{lemma}
\begin{proof}
Each vertex added to $S$ belongs to some $A_r\subseteq M_r$, hence lies on a
positive-flow path of $(x,f)$. The price bound holds trivially if
$\mathcal A=\varnothing$, so assume $\mathcal A\neq\varnothing$ and note
$|\mathcal A|\le 2hJ$. Let $H_m := \sum_{k=1}^m 1/k$ denote the $m$-th harmonic
number.

When the greedy algorithm picks $v$ covering $d_v>0$ newly covered sets $A_r$,
charge each such row $r$ the unit price $q_r := b_v/d_v$, so
$b(S)=\sum_{A_r\in\mathcal A} q_r$. Fix any $v\in V$ and let $m_v\le 2hJ$ be the
number of sets in $\mathcal A$ containing $v$, ordered by the iteration in which
they are covered. When the $(m_v-k+1)$-st set $A_r$ containing $v$ is covered
($1\le k\le m_v$), at least $k$ sets containing $v$ remain uncovered, so the
greedy choice ensures $q_r\le b_v/k$. Summing over all $A_r$ containing $v$ gives
$\sum_{A_r\in\mathcal A:\, v\in A_r} q_r \le b_v H_{m_v} \le b_v H_{2hJ}$. Because
$4\sum_{v\in A_r} x_v \ge 1$ for every $A_r\in\mathcal A$, we obtain
\begin{equation*}
  b(S) = \sum_{A_r\in\mathcal A} q_r
  \le \sum_{A_r\in\mathcal A} q_r \left(4\sum_{v\in A_r} x_v\right)
  = 4\sum_{v\in V} x_v \sum_{A_r\in\mathcal A:\, v\in A_r} q_r
  \le 4 H_{2hJ} \sum_{v\in V} b_v x_v = 4 H_{2hJ} B.
\end{equation*}
Finally, $2h\le 2^H$ and $J\le H\le 2^H$ give $2hJ\le 2^{2H}$. Using
$H_m\le 1+\ln m$ and $H\ge 1$, we have
$H_{2hJ}\le 1+(2\ln 2)H\le (1+2\ln 2)H < 3H$, so $b(S)\le 4H_{2hJ}B\le 12HB$.
\end{proof}

Define the \emph{residual buying prices} after buying $S$ by $\bar b_v := 0$ for
$v\in S$ and $\bar b_v := b_v$ for $v\in V\setminus S$. For any walk $W$ in $G$,
its residual buying price $\bar b(W) := \sum_{v\in V(W)} \bar b_v$ counts each
distinct vertex of $W$ once.

Now assign every row $r=(i,z,j)$ to a center $c_j(z)$ and build a connecting walk
$A_j(z)$, called its \emph{arm}, from $z$ to the representative vertex of
$c_j(z)$. If $r$ created the center $c=(z,j)$, keep $c_j(z)=c$ and let $A_j(z)$ be
the trivial zero-edge walk $(z)$. Otherwise $A_r\in\mathcal A$ is covered by $S$.
Pick a vertex $v\in S\cap A_r$, let $c=(z',j)$ be the earlier center recorded at
$v$ (created by an earlier row $r'=(i',z',j)$ at level $j$), set $c_j(z):=c$, and
let $A_j(z)$ follow $W_{r,v}$ from $z$ to $v$ and then $W_{r',v}$ in reverse from
$v$ to $z'$.

\begin{lemma}[Properties of residual arms]\label{lem:arms}
For every row $r=(i,z,j)$, the assigned center $c=c_j(z)$ and arm $A_j(z)$ satisfy
\begin{equation*}
  u(c)\le U_i, \qquad
  \bar b(A_j(z)) \le 2\tau_j, \qquad
  \ell(A_j(z)) \le U_i + u(c) \le 2U_i,
\end{equation*}
and $A_j(z)$ lies in the positive-flow support of $(x,f)$.
\end{lemma}
\begin{proof}
If $r$ created $c=(z,j)$, then $u(c)=U_i$. Because $z$ is a private terminal leaf
lying on every path in $\mathcal P_i^+$, the zero-edge walk $(z)$ lies in the
positive-flow support and satisfies $\bar b(A_j(z))=0$ and $\ell(A_j(z))=0$.

Otherwise $A_j(z)$ concatenates $W_{r,v}$ and the reverse of $W_{r',v}$ at
$v\in S\cap A_r$, where $r'=(i',z',j)$ preceded $r$ in nondecreasing order of $U$,
so $u(c)=U_{i'}\le U_i$. Because $v\in S$, we have $\bar b_v=0$. On both
$W_{r,v}$ and $W_{r',v}$, the vertices strictly before $v$ have original buying
prices summing to strictly less than $\tau_j$, so
$\bar b(A_j(z))\le \bar b(W_{r,v})+\bar b(W_{r',v}) < 2\tau_j$. For length,
concatenating at $v$ gives
$\ell(A_j(z))=\ell(W_{r,v})+\ell(W_{r',v})-\ell_v\le U_i+U_{i'}=U_i+u(c)\le 2U_i$.
Every vertex and edge of $W_{r,v}$ and $W_{r',v}$ belongs to a path in
$\mathcal R_i\cup\mathcal R_{i'}$ and thus lies in the positive-flow support of
$(x,f)$.
\end{proof}

\subsection{Geometric center paths and local length rounding}
\label{sec:center-paths}
We package all non-direct requests into an abstract tree-spanner problem to
connect each request's entire center sequence simultaneously. First we state the
abstract setup and spanner theorem.

Let $\mathcal V$ be a set of $N\ge 1$ abstract \emph{points}, where each point
$v\in\mathcal V$ has a positive rational price $p(v)>0$ and a nonnegative rational
length allowance $u(v)\ge 0$, with total price $P:=\sum_{v\in\mathcal V} p(v)$.
Let $\mathcal T$ be a finite family of finite trees whose nodes are
\emph{occurrences} of points in $\mathcal V$ (a point may occur many times across
and within trees). Write $p(x)$ and $u(x)$ for the price and allowance of the
point represented by occurrence $x$.

Give each edge $uv$ of a tree $T\in\mathcal T$ weight $\min\{p(u),p(v)\}$. For
occurrences $x,y$ in $T$, define $d_T(x,y)$ as the maximum edge weight along the
tree path from $x$ to $y$ in $T$,
\begin{equation*}
  d_T(x,y) := \max_{uv\text{ on the path }x\leadsto y\text{ in }T}
  \min\{p(u),p(v)\},
\end{equation*}
with $d_T(x,x):=0$. Suppose each tree $T\in\mathcal T$ has a label $L_T\ge 0$
satisfying $u(x)\le L_T$ for every occurrence $x$ in $T$, and a rounded label
$W_T\ge L_T$ such that $W_T=0$ whenever $L_T=0$ and any two distinct positive
rounded labels have ratio at least $6$. Suppose also that for every $T\in\mathcal T$
and every pair of occurrences $x,y$ in $T$, an undirected abstract \emph{link}
between the points of $x$ and $y$ is available with assigned link cost at most
$d_T(x,y)$ and assigned link length at most $u(x)+3L_T+u(y)$ (two occurrences of
the same point need no link). Call such an input $(\mathcal V,\mathcal T)$,
together with its point prices, allowances, labels, rounded labels, and available
links, a \emph{priced tree family}. Given a set of selected links, let $\dist(x,y)$
be the shortest-path length between the points of $x$ and $y$ in the abstract
graph of selected links (with $\dist(x,y)=0$ when $x$ and $y$ represent the same
point), and define the \emph{augmented distance}
\begin{equation*}
  d^+(x,y) := u(x) + \dist(x,y) + u(y).
\end{equation*}

\begin{theorem}[Spanner for a family of trees]\label{thm:tree}
For any priced tree family $(\mathcal V,\mathcal T)$ on $N\ge 1$ points of total
price $P$, a deterministic strongly polynomial algorithm selects links of total
cost at most $5P$ such that every tree $T\in\mathcal T$ and every pair of
occurrences $x,y$ in $T$ satisfy
\begin{equation*}
  d^+(x,y) \le (22 + 40\log N)\,W_T.
\end{equation*}
\end{theorem}

We prove \Cref{thm:tree} in \Cref{sec:spanner-proof}. First we instantiate it with
our centers. Let $\mathcal V$ be the set of all $N$ centers created across levels
$0,\dots,J-1$, giving each center $c=(z,j)$ price $p(c):=10\tau_j$ and allowance
$u(c)$ from \Cref{sec:cover-arms}. By \Cref{lem:centers}, $N<6h$ and $P\le 40HB$.
For each non-direct request $i$ with top level $k=k_i$, define its \emph{center
path} $T_i$ as the path tree on $2k+2$ distinct occurrences listed in order as
\begin{equation*}
  c_0(s_i),\ c_1(s_i),\ \dots,\ c_k(s_i),\ c_k(t_i),\ \dots,\ c_1(t_i),\ c_0(t_i)
\end{equation*}
(\Cref{fig:overview}), with label $L_{T_i}:=U_i$. By \Cref{lem:arms}, every
occurrence $\alpha$ on $T_i$ satisfies $u(\alpha)\le U_i=L_{T_i}$.

\begin{lemma}[Realizing links on geometric center paths]\label{lem:links}
For every non-direct request $i$ and any two occurrences $\alpha,\beta$ on the
center path $T_i$, there is a walk $W$ in the positive-flow support of $(x,f)$
between the representatives of $\alpha$ and $\beta$ such that
$\bar b(W)\le d_{T_i}(\alpha,\beta)$ and
$\ell(W)\le u(\alpha)+3L_{T_i}+u(\beta)$.
\end{lemma}
\begin{proof}
If $\alpha$ and $\beta$ represent the same center $c=(z,j)$, their shared
representative $z$ is a private terminal leaf in the positive-flow support, so
the trivial zero-edge walk $(z)$ has $\bar b((z))=0$ and $\ell((z))=0$. Assume
now that $\alpha$ and $\beta$ represent distinct centers, and set $k=k_i$.

First suppose $\alpha$ and $\beta$ lie on the same side of the middle edge
$c_k(s_i)c_k(t_i)$, say $\alpha=c_j(s_i)$ and $\beta=c_{j'}(s_i)$ with
$0\le j<j'\le k$ (the side of $t_i$ is identical). Let $W$ reverse $A_j(s_i)$ from
the representative of $\alpha$ to $s_i$ and follow $A_{j'}(s_i)$ from $s_i$ to the
representative of $\beta$. Using $\tau_j\le\tau_{j'}/4$, $\tau_{j'}=4\tau_{j'-1}$,
and \Cref{lem:arms}, we get
\begin{equation*}
  \bar b(W) \le \bar b(A_j(s_i)) + \bar b(A_{j'}(s_i))
  \le 2\tau_j + 2\tau_{j'}
  \le \frac{5}{2}\tau_{j'} = 10\tau_{j'-1}.
\end{equation*}
The last edge on the path $\alpha\leadsto\beta$ in $T_i$ joins $c_{j'-1}(s_i)$ to
$c_{j'}(s_i)$ and has weight $10\tau_{j'-1}=d_{T_i}(\alpha,\beta)$. By
\Cref{lem:arms},
$\ell(W)\le \ell(A_j(s_i))+\ell(A_{j'}(s_i))\le u(\alpha)+2L_{T_i}+u(\beta)$.

Second suppose $\alpha$ and $\beta$ lie on opposite sides of the middle edge, say
$\alpha=c_j(s_i)$ and $\beta=c_{j'}(t_i)$ with $0\le j,j'\le k$. Let $W$ reverse
$A_j(s_i)$ to $s_i$, follow $Q_i$ from $s_i$ to $t_i$, and follow $A_{j'}(t_i)$ to
the representative of $\beta$. By \Cref{lem:arms} and \eqref{eq:top-level},
\begin{equation*}
  \bar b(W) \le \bar b(A_j(s_i)) + b(Q_i) + \bar b(A_{j'}(t_i))
  \le 2\tau_j + 4\tau_k + 2\tau_{j'} \le 8\tau_k < 10\tau_k.
\end{equation*}
The path $\alpha\leadsto\beta$ in $T_i$ crosses the middle edge $c_k(s_i)c_k(t_i)$
of weight $10\tau_k=d_{T_i}(\alpha,\beta)$. By \Cref{lem:retained,lem:arms},
$\ell(W)\le (U_i+u(\alpha))+U_i+(U_i+u(\beta))=u(\alpha)+3L_{T_i}+u(\beta)$. In
both cases every vertex and edge of the constituent arms and $Q_i$ lies in the
positive-flow support of $(x,f)$.
\end{proof}

We instantiate \Cref{thm:tree} by assigning each available abstract link between
occurrences $\alpha,\beta$ on a center path $T_i$ link cost
$\bar b(W)\le d_{T_i}(\alpha,\beta)$ and link length
$\ell(W)\le u(\alpha)+3L_{T_i}+u(\beta)$, where $W$ is the realizing walk from
\Cref{lem:links}.

To satisfy the ratio-$6$ spacing condition of \Cref{thm:tree} strongly
polynomially without evaluating logarithms, sort the distinct positive values
among $\{U_i : i\in[h]\}$ as $0<L^{(1)}<L^{(2)}<\dots<L^{(q)}$. Partition this
list into maximal contiguous \emph{runs} by cutting between $L^{(t)}$ and
$L^{(t+1)}$ whenever $L^{(t+1)}>64 L^{(t)}$. For a run starting at $a$, round
every $L$ in that run upward to $W(L):=a\cdot 8^r$, where $r\ge 0$ is the smallest
integer with $a\cdot 8^r\ge L$. Set $W(0):=0$ and $W_{T_i}:=W(U_i)$.

\begin{lemma}[Local ratio-$8$ length grid]\label{lem:grid}
The map $W$ satisfies $W(0)=0$ and $L\le W(L)<8L$ for every positive label $L$.
Any two distinct positive rounded labels have ratio at least $8$ (hence at least
$6$). Moreover, every exponent satisfies $0\le r\le 2h-2$, so all rounded labels
are computed strongly polynomially with bit length increased by at most $6h$ bits.
\end{lemma}
\begin{proof}
For $L>0$ in a run starting at $a$, either $r=0$ and $W(L)=a=L<8L$, or $r\ge 1$
and minimality gives $a\cdot 8^{r-1}<L$, so $W(L)<8L$.

Let $W_1<W_2$ be two distinct positive rounded labels. Within the same run they
are distinct powers of $8$ times $a$, so $W_2/W_1\ge 8$. Across different runs,
let $L_1$ round to $W_1$ and let $a_2$ start $W_2$'s run. Because a cut separates
them, $a_2>64L_1$, so $W_2\ge a_2>64L_1>8W_1$.

In a run of $m\le h$ distinct labels starting at $a$, consecutive labels grow by
at most $64=8^2$, so every label satisfies $L\le 8^{2(m-1)}a$. Thus
$0\le r\le 2(m-1)\le 2h-2$. Multiplying $a$ by $8$ at most $2h-2$ times computes
$W(L)$ without logarithms and adds fewer than $6h$ numerator bits.
\end{proof}

\subsection{Proof of the tree spanner theorem}\label{sec:spanner-proof}
We prove \Cref{thm:tree} in four stages covering star merging across length
buckets, breadth-first ball growing within one bucket, affordable exits and rising
plans within a layer, and the one-link-per-cluster packet sweep.

\subsubsection*{Length scales, activities, and star merging}
Group the trees in $\mathcal T$ into \emph{buckets} sharing a rounded label $W$,
and process nonempty buckets in increasing order of $W$. Maintain a partition
$\mathcal C$ of the $N$ points into \emph{clusters}, initially singletons. Measure
\emph{old} cluster distances $\dist_{\mathrm{merge}}$ and old augmented distances
$d^+_{\mathrm{merge}}(x,y):=u(x)+\dist_{\mathrm{merge}}(x,y)+u(y)$ using only
merge links bought in strictly earlier buckets. We maintain the \emph{bucket
invariant} that at the start of bucket $W$, every nonsingleton cluster
$C\in\mathcal C$ and every singleton cluster meeting a tree in bucket $W$ has old
augmented diameter $\max_{v,w\in C} d^+_{\mathrm{merge}}(v,w)\le 2W$. Initially
every cluster is a singleton $\{v\}$, and if $\{v\}$ meets $T$ in bucket $W$, then
$d^+_{\mathrm{merge}}(v,v)=2u(v)\le 2L_T\le 2W$.

Freeze $\mathcal C$ during bucket $W$ and apply the merges computed below only
after bucket $W$ finishes. For any occurrence $x$, let $[x]\in\mathcal C$ be the
starting cluster of its point. Define cluster \emph{activity} $a(C)$, maximum
price $m(C)$, bucket activity $M_W$, and global potential $\Phi$ by
\begin{align*}
  a(C) &:= \max\{\min\{p(x),p(y)\} : x,y \text{ in a tree } T \text{ of bucket } W,
           \ [x]=C,\ [y]\neq C\},\\
  m(C) &:= \max_{v\in C} p(v), \qquad
  M_W := \sum_{C\in\mathcal C} a(C), \qquad
  \Phi := \sum_{C\in\mathcal C} m(C),
\end{align*}
with $\max\varnothing:=0$. Always $0\le a(C)\le m(C)$. Call $C$ \emph{active} if
$a(C)>0$, which holds precisely when some tree in bucket $W$ meets both $C$ and
another cluster because all point prices are positive.

\begin{lemma}[Merging price and diameter bound]\label{lem:forest}
In bucket $W$, one can deterministically select merge links of total cost at most
the resulting potential decrease $\Delta\Phi_W$ such that $\Delta\Phi_W\ge M_W/2$
and every newly merged cluster has augmented diameter at most $12W$ (using merge
links from this and earlier buckets). Consequently, the bucket invariant holds at
the next bucket, $\sum_W M_W\le 2P$, and all merge links combined cost at most
$P$.
\end{lemma}
\begin{proof}
In each tree $T$ of bucket $W$, fix a strict total order $\prec$ on occurrences of
$T$ by nondecreasing price $p(\cdot)$, breaking ties by occurrence index, and root
$T$ at its $\prec$-maximum occurrence $r_T$. For each nonroot occurrence $x$ in
$T$, let $y$ be its closest ancestor with $x\prec y$. Whenever $[x]\neq [y]$, keep
the link $xy$ as a \emph{candidate} of weight $w(xy):=p(x)$. Every internal
occurrence $z$ strictly between $x$ and $y$ on $x\leadsto y$ satisfies $z\prec x$
and hence $p(z)\le p(x)\le p(y)$. Every edge on $x\leadsto y$ therefore has an
endpoint priced at most $p(x)$, giving $d_T(x,y)\le p(x)=w(xy)$, so the link costs
at most $w(xy)$ while both endpoints have price at least $w(xy)$.

We verify that for every active cluster $C$, the maximum weight of an incident
candidate equals $a(C)$. Every candidate $xy$ crossing $C$ has weight
$p(x)=\min\{p(x),p(y)\}\le a(C)$. Conversely, pick a tree $T$ in bucket $W$ with
occurrences $u,v$ satisfying $[u]=C$, $[v]\neq C$, and $\min\{p(u),p(v)\}=a(C)$.
Split the occurrences of $T$ into those in $C$ and those outside $C$, and let $x$
be the $\prec$-maximum occurrence on the side avoiding $r_T$. Its first ancestor
$y$ with $x\prec y$ lies on $r_T$'s side, so $xy$ is a candidate crossing $C$, and
one of $u,v$ lies on $x$'s side, giving $w(xy)=p(x)\ge \min\{p(u),p(v)\}=a(C)$.

Order all candidates globally by nonincreasing weight, breaking ties by a fixed
strict order. Let each active cluster $C$ choose its first incident candidate
$e_C$, so $w(e_C)=a(C)$. Consider the multigraph $K$ on $\mathcal C$ formed by the
distinct chosen candidates $\{e_C : a(C)>0\}$. On any cycle of length at least $2$
in $K$ (including parallel edges), the unique edge appearing last in the global
order has both endpoints incident to earlier cycle edges, so neither endpoint
could have chosen it. Hence $K$ is a simple forest.

Bipartition $K$ into independent sets $X$ and $Y$ with
$\sum_{C\in X} a(C)\ge \sum_{C\in Y} a(C)$, so $\sum_{C\in X} a(C)\ge M_W/2$. For
each active $C\in X$, buy $e_C$. Because $X$ is independent, these bought links
form vertex-disjoint stars centered in $Y$ with active leaves in $X$. Every
cluster in a star meets a tree of bucket $W$ and thus has old augmented diameter
at most $2W$ by the bucket invariant.

Consider one star with center $C_0\in Y$ and active leaves $C_1,\dots,C_t\in X$
($t\ge 1$), merged into $C':=C_0\cup C_1\cup\dots\cup C_t$. Its links cost at most
$\sum_{j=1}^t a(C_j)$, and its potential drop is
\begin{equation*}
  \Delta\Phi(C') = m(C_0) + \sum_{j=1}^t m(C_j)
  - \max\{m(C_0),m(C_1),\dots,m(C_t)\}.
\end{equation*}
If $C_0$ attains the maximum, then $\Delta\Phi(C')=\sum_{j=1}^t m(C_j)\ge
\sum_{j=1}^t a(C_j)$. If some leaf $C_{j^*}$ attains the maximum, then
$m(C_0)\ge a(C_{j^*})$ because $e_{C_{j^*}}$ joins $C_{j^*}$ to $C_0$ with both
endpoints priced at least $w(e_{C_{j^*}})=a(C_{j^*})$, so
$\Delta\Phi(C')=m(C_0)+\sum_{j\neq j^*} m(C_j)\ge \sum_{j=1}^t a(C_j)$. Summing
over all stars yields $\Delta\Phi_W\ge \sum_{C\in X} a(C)\ge M_W/2$ and star link
cost at most $\Delta\Phi_W$.

To bound the augmented diameter of $C'$, take any two points $v,w\in C'$. Joining
their starting clusters inside the star uses at most $2$ new star links and at
most $3$ old cluster walks. In the worst case of $2$ star links $(a_1,b_1)$ and
$(b_2,a_2)$ through $C_0$, each star link has length at most $3W$ plus its two
endpoint allowances. Pairing endpoint allowances with the adjacent old cluster
walks gives
\begin{align*}
  u(v) + \dist_{\mathrm{merge}}^{\mathrm{new}}(v,w) + u(w)
  &\le d^+_{\mathrm{merge}}(v,a_1) + 3W + d^+_{\mathrm{merge}}(b_1,b_2)
       + 3W + d^+_{\mathrm{merge}}(a_2,w)\\
  &\le 2W + 3W + 2W + 3W + 2W = 12W.
\end{align*}
Every later bucket $W'>W$ satisfies either $W=0$ (so $12W=0\le 2W'$) or
$W'\ge 6W$ (so $12W\le 2W'$). Unmerged nonsingletons keep diameter at most
$2W<2W'$, and singletons meeting bucket $W'$ have diameter at most $2W'$,
preserving the bucket invariant. Since $\Phi$ starts at $P$ and stays nonnegative,
$\sum_W \Delta\Phi_W\le P$, yielding $\sum_W M_W\le 2P$ and total merge cost at
most $P$.
\end{proof}

\subsubsection*{Covering a bucket by growing balls}
Keep $\mathcal C$ and activities $a(C)$ frozen while serving bucket $W$. Discard
every tree lying wholly inside one starting cluster $C\in\mathcal C$, because the
bucket invariant already gives $d^+(x,y)\le d^+_{\mathrm{merge}}(x,y)\le 2W$ for
all its occurrences.

While some tree remains, form the unweighted \emph{projected graph}
$H_{\mathrm{proj}}$ on $\mathcal C$ by placing a clique on the clusters visited by
each remaining tree. Every nonisolated cluster $C$ in $H_{\mathrm{proj}}$ meets a
remaining tree visiting at least two clusters, so $a(C)>0$. Pick a nonisolated
cluster $r$ maximizing $a(r)$. For $j\ge 0$, let $\mathcal B_j$ be the set of
clusters at hop distance at most $j$ from $r$ in $H_{\mathrm{proj}}$, and write
$a(\mathcal B_j):=\sum_{C\in\mathcal B_j} a(C)$. Let $j\ge 0$ be the smallest
integer with
\begin{equation}\label{eq:ball-stop}
  a(\mathcal B_{j+1}) \le 2\,a(\mathcal B_j).
\end{equation}
Failure of \eqref{eq:ball-stop} for $0\le t<j$ gives $a(\mathcal B_j)\ge 2^j a(r)$
by induction. Every cluster in $\mathcal B_j$ is nonisolated and hence satisfies
$a(C)\le a(r)$, so $a(\mathcal B_j)\le |\mathcal B_j|a(r)\le N a(r)$. Dividing by
$a(r)>0$ yields $2^j\le N$ and thus $j\le\log N$.

Let $D$ be the maximum distance from $r$ in $\mathcal B_{j+1}$. Since $r$ is
nonisolated, $1\le D\le j+1\le 1+\log N$ and $\mathcal B_D=\mathcal B_{j+1}$.
Below (\Cref{lem:ball}) we connect every cluster of $\mathcal B_D$ to $r$ using
links of total cost at most $a(\mathcal B_D)\le 2a(\mathcal B_j)$. We then remove
all clusters of the inner ball $\mathcal B_j$ and all remaining trees meeting
$\mathcal B_j$ from the planning instance, keeping all bought links. Because each
removed tree projects to a clique in $H_{\mathrm{proj}}$ meeting $\mathcal B_j$,
all of its clusters lie in $\mathcal B_{j+1}=\mathcal B_D$. Because the deleted
inner balls $\mathcal B_j$ are pairwise disjoint, total ball-routing cost in
bucket $W$ is at most $2M_W$.

\subsubsection*{Affordable exits and within-layer plans}
Fix one outer ball $\mathcal B_D$ of radius $D\ge 1$ around $r$, and call clusters
at distance $d$ from $r$ \emph{layer $d$}. For any $d\in\{1,\dots,D\}$, call a
remaining tree meeting both layer $d-1$ and layer $d$ a \emph{layer-$d$ tree},
and call a link from a layer-$d$ tree connecting a cluster $C$ in layer $d$ to a
cluster in the preceding layer $d-1$ an \emph{exit link} for $C$.

Fix $d\in\{1,\dots,D\}$. Every cluster $C$ in layer $d$ has a neighbor in layer
$d-1$ in $H_{\mathrm{proj}}$ and thus occurs in a layer-$d$ tree $T$. Because $T$
projects to a clique meeting both layer $d-1$ and layer $d$, every occurrence of
$T$ lies in layer $d-1$ or layer $d$. Root each layer-$d$ tree $T$ at an arbitrary
occurrence in layer $d-1$. For each occurrence $x$ of $T$ in layer $d$, let $y(x)$
be its closest ancestor in layer $d-1$. Every occurrence $x'$ on $x\leadsto y(x)$
before $y(x)$ lies in layer $d$ and has $y(x')=y(x)$. Call a cluster $C$ in layer
$d$ \emph{exceptional} if some layer-$d$ tree $T$ contains an occurrence $x$ with
$[x]=C$ and $p(x)>a(C)$, and \emph{ordinary} otherwise (so $p(x)\le a(C)$ for
every occurrence $x$ of $C$ in every layer-$d$ tree).

\begin{lemma}[Affordable exits for exceptional clusters]\label{lem:high}
Every exceptional cluster $C$ in layer $d$ admits an exit link of cost at most
$a(C)$.
\end{lemma}
\begin{proof}
Let $T$ be a layer-$d$ tree with an occurrence $x$ satisfying $[x]=C$ and
$p(x)>a(C)$. Every occurrence $w$ in $T$ with $p(w)>a(C)$ must satisfy $[w]=C$,
else $x,w$ would cross $C$ with $\min\{p(x),p(w)\}>a(C)$, contradicting the
definition of $a(C)$. Because $[y(x)]$ lies in layer $d-1$, we have
$[y(x)]\neq C$ and thus $p(y(x))\le a(C)$. Let $z$ be the last occurrence on
$x\leadsto y(x)$ with $p(z)>a(C)$. Then $[z]=C$, $z$ strictly precedes $y(x)$, and
every occurrence strictly after $z$ on $z\leadsto y(x)$ has price at most $a(C)$.
Hence $d_T(z,y(x))\le a(C)$, so the link from $z$ to $y(x)$ is an exit link for
$C$ of cost at most $a(C)$.
\end{proof}

Pre-buy one exit link from \Cref{lem:high} for every exceptional cluster $C$ in
layer $d$, at cost at most $a(C)$ each.

For each ordinary cluster $C$ in layer $d$, pick one layer-$d$ tree $T$ and one
occurrence $x_0$ in $T$ with $[x_0]=C$, set $y:=y(x_0)$, and build the \emph{plan}
$x_0,x_1,\dots,x_s$ along $x_0\leadsto y$. From an ordinary stop $x_j$ in
$C_j:=[x_j]$ of layer $d$, apply the first applicable rule.
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em]
  \item If $d_T(x_j,y)\le a(C_j)$, set $x_{j+1}:=y$ and finish ($s=j+1$).
  \item Otherwise $d_T(x_j,y)>a(C_j)$. Let $x_{j+1}$ be the first occurrence
  strictly after $x_j$ on $x_j\leadsto y$ with $p(x_{j+1})>a(C_j)$.
\end{enumerate}
In Rule~(2), some edge on $x_j\leadsto y$ has both endpoints priced strictly above
$a(C_j)$. Because $C_j$ is ordinary, $p(x_j)\le a(C_j)$, so that edge's earlier
endpoint lies strictly after $x_j$ and strictly before $y$. Thus $x_{j+1}$ exists
and $[x_{j+1}]$ lies in layer $d$. Every occurrence strictly before $x_{j+1}$ on
$x_j\leadsto x_{j+1}$ has price at most $a(C_j)$, so
\begin{equation}\label{eq:local-step}
  d_T(x_j,x_{j+1}) \le a(C_j)
\end{equation}
holds in both rules. In Rule~(2), $p(x_{j+1})>a(C_j)$ forces
$C_{j+1}:=[x_{j+1}]\neq C_j$ because $C_j$ is ordinary. If $C_{j+1}$ is
exceptional, end the plan at $x_{j+1}$ ($s=j+1$). If $C_{j+1}$ is ordinary, then
$a(C_{j+1})\ge p(x_{j+1})>a(C_j)$, and we continue from $x_{j+1}$. Each step moves
strictly closer to $y$, so the plan terminates.

Because $a(C_0)<a(C_1)<\dots<a(C_{s-1})$ strictly increase along ordinary stops,
taking the maximum of \eqref{eq:local-step} over $i\le t\le j$ ($0\le i\le j<s$)
yields
\begin{equation}\label{eq:spoke}
  d_T(x_i,x_{j+1}) = \max_{i\le t\le j} d_T(x_t,x_{t+1})
  \le \max_{i\le t\le j} a(C_t) = a(C_j).
\end{equation}
Hence a single direct link from any earlier stop $x_i$ on the plan to $x_{j+1}$
costs at most $a(C_j)$, which the cluster $C_j$ being processed can afford.

\subsubsection*{One link per cluster}
We route all clusters in $\mathcal B_D$ to $r$ by sweeping layers from $D$ down to
$1$, buying one link per nonroot cluster. A \emph{hop} is one link bought in
bucket $W$ between two distinct clusters of $\mathcal C$.

\begin{lemma}[Routing a ball with one link per cluster]\label{lem:ball}
For any outer ball $\mathcal B_D$ of radius $D\ge 1$ around $r$, links of total
cost at most $a(\mathcal B_D)$ suffice to give every cluster in $\mathcal B_D$ a
projected walk to $r$ using at most $D$ exit links and at most $D+2\log N$ other
hops.
\end{lemma}
\begin{proof}
Place $1$ unit of mass at every cluster $C\in\mathcal B_D$, for total mass
$|\mathcal B_D|\le N$. Sweep layers $d=D,D-1,\dots,1$ (\Cref{alg:ball-sweep}). At
the start of layer $d$, combine all units at each cluster $C$ of layer $d$ (its
own unit plus arrivals from deeper layers) into one \emph{packet} whose
\emph{mass} is its unit count. Packets keep their full mass across layer
boundaries and are never split. Only plans and origins reset upon entering a new
layer.

For each ordinary cluster $C$ in layer $d$, initialize the packet starting at $C$
with $C$'s plan $(x_0,\dots,x_s)$ and \emph{origin} $x_0$. Leave packets at
exceptional clusters waiting until all ordinary clusters of layer $d$ are
processed. Process ordinary clusters $C$ of layer $d$ in nondecreasing order of
$a(C)$, breaking ties arbitrarily. Because every step between two ordinary stops
strictly increases $a(\cdot)$, all packets arriving at $C$ from ordinary clusters
in layer $d$ arrive before $C$ is processed.

When processing an ordinary cluster $C$, collect all packets at $C$ (the packet
starting layer $d$ at $C$ plus all arriving packets). Let their masses be
$m_1,\dots,m_k$, let $M:=\sum_{q=1}^k m_q$, and pick a \emph{winning} packet of
maximum mass $m:=\max_q m_q$. Let $x_j$ be the winning packet's current stop in
$C$ and $x_i$ ($i\le j$) be its current origin on that plan. Merge all present
packets into one packet of mass $M$ following the winning plan from $x_j$ onward,
updating its origin by two cases.
\begin{itemize}
  \item \emph{Restart ($M\ge 2m$).} Set the new origin to $x_j$ (in $C$).
  \item \emph{Keep origin ($M<2m$).} Keep the winning packet's origin $x_i$.
\end{itemize}
Buy the direct link in the winning plan's tree $T$ from the resulting origin
($x_j$ or $x_i$) to the next stop $x_{j+1}$ of the winning plan, and move the
merged packet to $[x_{j+1}]$. By \eqref{eq:spoke}, this link costs at most $a(C)$.
If $x_{j+1}=y$, it is an exit link into layer $d-1$. Otherwise $[x_{j+1}]$ is an
unprocessed ordinary cluster of larger activity or a waiting exceptional cluster
in layer $d$. After processing all ordinary clusters of layer $d$, send all packets
waiting at each exceptional cluster $C$ across $C$'s preselected exit link (cost
at most $a(C)$) into layer $d-1$.

Every cluster $C\in\mathcal B_D\setminus\{r\}$ buys one link of cost at most
$a(C)$ and $r$ buys none, so the total cost is at most $a(\mathcal B_D)$.

\begin{figure}[ht!]
\centering
\begin{tikzpicture}[x=1.45cm,y=.78cm,>=Stealth,
  every node/.style={font=\small},line cap=round,
  dot/.style={circle,inner sep=2pt,fill=black}]
  \node[dot,label=left:{old origin $s$}] (s) at (0,1) {};
  \node[dot,label=left:{winning origin $t$}] (t) at (0,-1) {};
  \node[dot,label=above:{meeting $C$}] (c) at (2.1,0) {};
  \node[dot,label=right:{next stop}] (v) at (4.4,-1) {};
  \draw[ForestGreen,very thick,->] (s)--(c);
  \draw[ForestGreen,very thick,->] (c)--(t);
  \draw[DarkRed,very thick] (t)--node[below]{new link charged to $C$} (v);
  \draw[Gray,dashed,->] (c)--node[above,sloped]{plan} (v);
\end{tikzpicture}
\caption{Meeting at an ordinary cluster $C$ when $M<2m$. Both $sC$ and $tC$ were
already bought at earlier steps, so a losing unit switches from $s$ to $t$ in at
most two non-exit hops through $C$, and the new link connects $t$ to the next
stop. When $M\ge 2m$, the origin restarts at $C$, every unit reaches $C$ in at
most one hop, and the new link starts at $C$.}
\label{fig:merge}
\end{figure}

Now trace a walk in the bought links from any starting cluster
$C_{\mathrm{start}}\in\mathcal B_D$ to $r$ by following the unit starting at
$C_{\mathrm{start}}$. We maintain the invariant that whenever this unit belongs to
a packet at an ordinary cluster $C$ with origin cluster $o$, it has a walk from
$C_{\mathrm{start}}$ to $o$ in the bought links. At the start of layer $d$, the
unit has a walk to its current cluster $C$. If $C$ is ordinary, its initial origin
is $C$ ($0$ extra hops). If $C$ is exceptional, it crosses $C$'s preselected exit
link directly to layer $d-1$ ($1$ exit link, $0$ other hops).

At a meeting at an ordinary cluster $C$, every participating packet $q$ with old
origin cluster $s$ either started layer $d$ at $C$ ($s=C$, $0$ hops) or arrived at
$C$ via the non-exit link $sC$ bought at its prior step ($1$ hop). The same holds
for the winning packet's origin cluster $t$.
\begin{itemize}
  \item At a restart ($M\ge 2m$), the new origin is $C$. This unit moves from its
  old origin $s$ to $C$ in at most $1$ already bought non-exit hop, and its packet
  mass rises from $m_q\le m\le M/2$ to $M$, at least doubling.
  \item Without a restart ($M<2m$), the new origin is $t$. If this unit is in the
  winning packet, its origin stays at $t$ ($0$ hops). If it is in a losing packet
  $q$, it moves $s\to C\to t$ via at most $2$ already bought non-exit hops
  (\Cref{fig:merge}), and its old mass satisfies $m_q\le M-m < M/2$, strictly more
  than doubling.
\end{itemize}
Exiting layer $d$ takes either a direct exit link from $o$ to layer $d-1$ ($1$
exit link, $0$ other hops) or a non-exit link from $o$ to an exceptional cluster
$C'$ followed by $C'$'s preselected exit link ($1$ non-exit link and $1$ exit
link).

Across all layers $D,\dots,1$ traversed by this unit, exiting each layer uses $1$
exit link and at most $1$ non-exit link, contributing at most $D$ exit links and
at most $D$ non-exit links. Each origin change uses at most $2$ non-exit hops and
at least doubles the unit's packet mass. Because that mass starts at $1$, never
decreases (even across layer boundaries), and never exceeds $|\mathcal B_D|\le N$,
at most $\log N$ origin changes occur across all layers combined, contributing at
most $2\log N$ non-exit hops. Hence $C_{\mathrm{start}}$ has a projected walk to
$r$ with at most $D$ exit links and at most $D+2\log N$ other hops.
\end{proof}

\begin{algorithm}[t]
\small
\KwIn{Outer ball $\mathcal B_D$ around $r$ with layers $0,\dots,D$, frozen
activities $a(C)$, and active trees.}
\KwOut{Bought links of total cost at most $a(\mathcal B_D)$ connecting every
cluster of $\mathcal B_D$ to $r$.}
\caption{Routing a ball with one link per cluster (\textsc{RouteBall})}
\label{alg:ball-sweep}
Place one unit of mass at every cluster $C\in\mathcal B_D$\;
\For{$d = D$ \KwTo $1$}{
  Combine all units at each cluster $C$ of layer $d$ into a single packet whose
  mass is its unit count\;
  Identify all exceptional clusters in layer $d$ and buy one exit link for each
  via \Cref{lem:high}\;
  For each ordinary cluster $C$ in layer $d$, build its plan and initialize its
  packet's origin at $C$'s start occurrence\;
  \ForEach{ordinary cluster $C$ in layer $d$ in nondecreasing order of $a(C)$}{
    Collect all packets at $C$, let $M$ be their total mass, and select a winning
    packet of largest mass $m$\;
    Merge all present packets into one packet of mass $M$ following the remaining
    suffix of the winning plan\;
    \eIf{$M\ge 2m$}{
      Set the merged packet's origin to the current occurrence of $C$ on the
      winning plan\;
    }{
      Keep the winning packet's origin\;
    }
    Buy the link from the resulting origin to the next stop $x_{j+1}$ of the
    winning plan and move the merged packet to $[x_{j+1}]$\;
  }
  For each exceptional cluster $C$ in layer $d$, send all waiting packets at $C$
  across its preselected exit link to layer $d-1$\;
}
\end{algorithm}

\subsubsection*{Completing the tree spanner proof}
\begin{proof}[Proof of \Cref{thm:tree}]
Ball routing in bucket $W$ costs at most $2M_W$. Adding the merge links from
\Cref{lem:forest} bounds the total cost of all selected links by
\begin{equation*}
  P + 2\sum_W M_W \le P + 2(2P) = 5P.
\end{equation*}

To bound $d^+(x,y)$ for any tree $T\in\mathcal T$ in bucket $W=W_T$ and any
occurrences $x,y$ in $T$, consider two cases. If $T$ lies in one starting cluster
of bucket $W$, the bucket invariant gives
$d^+(x,y)\le d^+_{\mathrm{merge}}(x,y)\le 2W\le (22+40\log N)W_T$.

Otherwise $T$ is removed during a ball $\mathcal B_D$ around $r$ with
$D\le 1+\log N$, and $[x],[y]\in\mathcal B_D$. Join the projected walks from $[x]$
to $r$ and from $r$ to $[y]$ given by \Cref{lem:ball}. This combined walk crosses
$k$ links $e_1,\dots,e_k$ bought in bucket $W$, where
\begin{equation*}
  k \le 2(2D + 2\log N) = 4D + 4\log N \le 4 + 8\log N.
\end{equation*}
If $k=0$, then $[x]=[y]$ and one old cluster walk gives $d^+(x,y)\le 2W$. For
$k\ge 1$, let link $e_t$ join points $a_t$ and $b_t$, with $[a_1]=[x]$,
$[b_t]=[a_{t+1}]$ for $1\le t<k$, and $[b_k]=[y]$. Connect $x$ to $a_1$, each
$b_t$ to $a_{t+1}$, and $b_k$ to $y$ by old merge walks inside their starting
clusters. Every cluster in $\mathcal B_D$ is nonisolated in $H_{\mathrm{proj}}$
and thus meets a tree in bucket $W$, so each of these $k+1$ old cluster walks has
old augmented length at most $2W$. Each link $e_t$ comes from bucket $W$ and has
length at most $u(a_t)+3W+u(b_t)$. Pairing link endpoint allowances with the
adjacent old cluster walks yields
\begin{align*}
  d^+(x,y)
  &\le d^+_{\mathrm{merge}}(x,a_1)
       + \sum_{t=1}^{k-1} d^+_{\mathrm{merge}}(b_t,a_{t+1})
       + d^+_{\mathrm{merge}}(b_k,y) + 3kW\\
  &\le (k+1)\cdot 2W + 3kW = (2 + 5k)W
   \le (22 + 40\log N)W_T.
\end{align*}

Finally, let $M_{\mathrm{occ}}$ be the total number of occurrences across
$\mathcal T$. There are at most $|\mathcal T|$ nonempty buckets, at most $N$ balls
per bucket, and at most $N$ layers per ball. Computing $d_T$, finding and sorting
candidates, bipartitioning the forest, growing BFS balls, testing
\eqref{eq:ball-stop}, building plans, and running \Cref{alg:ball-sweep} use
arithmetic operations and comparisons polynomial in $N$ and $M_{\mathrm{occ}}$,
never evaluating $\log N$. Tests in \eqref{eq:ball-stop} compare sums of at most
$N$ point prices, and tests in \Cref{alg:ball-sweep} compare integers in
$\{1,\dots,N\}$, so all intermediate bit lengths stay polynomial in the encoding
length of the input prices.
\end{proof}

\subsection{Completing the rounding proof}\label{sec:complete-rounding}
We assemble the rounding procedure (\Cref{alg:rounding}) and prove its explicit
buying and per-request length bounds, support containment, and strongly polynomial
complexity.

\begin{algorithm}[t]
\small
\KwIn{Node-cost graph $G=(V,E)$ with private terminal leaves
(\Cref{lem:node-reduction}), and a feasible rational LP solution $(x,f)$ with
positive-flow simple path lists $\mathcal P_i^+$ (from \Cref{lem:lp-solution} if
given as a compact arc-flow solution).}
\KwOut{One simple $s_i$--$t_i$ path $P_i$ for every $i\in[h]$.}
\caption{Deterministic strongly polynomial rounding (\textsc{RoundLP})}
\label{alg:rounding}
\If{$B=0$}{
  For each $i\in[h]$, return a shortest path $P_i\in\mathcal P_i^+$\;
}
For each $i\in[h]$, sort $\mathcal P_i^+$ by length, compute $U_i$ and
$\mathcal R_i$, and pick a cheapest retained path $Q_i\in\mathcal R_i$\;
Set $H=\lceil\log(2h)\rceil$, $J=\lceil H/2\rceil$, and $\tau_j=4^j B/h$ for
$0\le j\le J$\;
Mark every request with $b(Q_i)\le\tau_0$ as direct. For each non-direct request
$i$, set $k_i=\max\{j:\tau_j<b(Q_i)\}$ and build rows $r=(i,z,j)$ with mark sets
$M_r$ and witness prefixes $W_{r,v}$\;
\For{$j=0$ \KwTo $J-1$}{
  Process all level-$j$ rows in nondecreasing order of $U_i$, creating centers
  when $\sum_{v\in A_r} x_v < 1/4$ and saving overlaps $A_r$ to $\mathcal A$
  otherwise\;
}
Run greedy weighted set cover on $\mathcal A$ to buy $S\subseteq V$, set residual
prices $\bar b_v=0$ on $S$ and $\bar b_v=b_v$ on $V\setminus S$, and fix all
center assignments $c_j(z)$ and arms $A_j(z)$\;
Initialize subgraph $F=(V(F),E(F))$ with $V(F)\gets S$ and $E(F)\gets\varnothing$\;
Add the vertices and edges of $Q_i$ to $F$ for every direct request $i$, and add
the vertices and edges of $A_0(s_i)$ and $A_0(t_i)$ to $F$ for every non-direct
request $i$\;
\If{at least one center exists ($N\ge 1$)}{
  Form the center paths $T_i$ with point prices $10\tau_j$, allowances
  $u(\cdot)$, and labels $L_{T_i}=U_i$, and round labels to $W_{T_i}=W(U_i)$ via
  \Cref{lem:grid}\;
  Run the spanner algorithm of \Cref{thm:tree} and add the vertices and edges of
  the realizing walk (\Cref{lem:links}) of each selected link to $F$\;
}
For each $i\in[h]$, compute a shortest $s_i$--$t_i$ path $P_i$ in the subgraph $F$
(breaking length ties by fewest edges), undo \Cref{lem:node-reduction}, and return
$P_1,\dots,P_h$\;
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:rounding}]
Apply \Cref{lem:node-reduction} to obtain a node-cost graph $G=(V,E)$ with
$O(|V|+|E|+h)$ vertices and edges. If the LP solution is given as a compact
arc-flow solution, apply \Cref{lem:lp-solution} first to obtain positive-flow
simple path lists $\mathcal P_i^+$ of size at most $2|E|$ per commodity without
increasing $B$, any $D_i$, or the positive-flow support. If $B=0$,
\Cref{lem:zero-buy} finishes the proof.

Assume $B>0$ and run \Cref{alg:rounding}. Let $F=(V(F),E(F))$ be the subgraph
union of the isolated cover vertices $S$, all direct paths $Q_i$, all bottom arms
$A_0(s_i)$ and $A_0(t_i)$ for non-direct requests, and the realizing walks
(\Cref{lem:links}) of all links selected by \Cref{thm:tree}. Each direct path $Q_i\in\mathcal R_i\subseteq\mathcal P_i^+$ lies in the
positive-flow support of $(x,f)$ by definition, and by
\Cref{lem:cover,lem:arms,lem:links}, every vertex in $S$, every bottom arm, and
every link realization also lies in the positive-flow support of $(x,f)$. Hence
both $V(F)$ and $E(F)$ are contained in the positive-flow support of $(x,f)$, and
every path $P_i$ computed inside $F$ has all its vertices and edges in that
support.

Because $\bar b_v=0$ on $S$ and $\bar b_v=b_v$ on $V\setminus S$, the total buying
price $b(V(F))$ is at most $b(S)$ plus the sum of the residual buying prices of
all added direct paths, bottom arms, and selected link realizations. By
\Cref{lem:cover}, $b(S)\le 12HB$. Each direct request contributes
$b(Q_i)\le\tau_0=B/h$, and each non-direct request contributes
$\bar b(A_0(s_i))+\bar b(A_0(t_i))\le 4\tau_0=4B/h$ by \Cref{lem:arms}, for at
most $4B$ combined. If $N\ge 1$, \Cref{thm:tree} and \Cref{lem:centers} bound the
total residual price of all selected link realizations by $5P\le 200HB$ (and $0$
if $N=0$). Since $H\ge 1$,
\begin{equation*}
  b\Bigl(\bigcup_{i=1}^h P_i\Bigr) \le b(V(F))
  \le 12HB + 200HB + 4B \le 216 H B.
\end{equation*}

Fix any request $i\in[h]$. To compute a shortest $s_i$--$t_i$ path $P_i$ in $F$
under vertex lengths, replace each edge $uv\in E(F)$ by directed arcs $(u,v)$ of
weight $\ell_v$ and $(v,u)$ of weight $\ell_u$, and run Dijkstra's algorithm from
$s_i$ (which has $\ell_{s_i}=0$), breaking distance ties by fewest edges. Because
vertex lengths are nonnegative, deleting cycles from any $s_i$--$t_i$ walk $W$ in
$F$ yields a simple $s_i$--$t_i$ path in $F$ of length at most $\ell(W)$, so
$\ell(P_i)\le\ell(W)$.

If request $i$ is direct, $Q_i$ is a subgraph of $F$, so
$\ell(P_i)\le\ell(Q_i)\le U_i\le 2D_i$ by \Cref{lem:retained}.

If request $i$ is non-direct, then $N\ge 1$. Let $\alpha_i:=c_0(s_i)$ and
$\beta_i:=c_0(t_i)$ be the two bottom occurrences on the center path $T_i$. Take a
shortest path of selected abstract links $e_1,\dots,e_r$ between the points of
$\alpha_i$ and $\beta_i$ in the abstract spanner of \Cref{thm:tree}, of total
abstract length $\dist(\alpha_i,\beta_i)$ (with $r=0$ and
$\dist(\alpha_i,\beta_i)=0$ if $\alpha_i$ and $\beta_i$ represent the same
center). Replace each link $e_t$ by its realizing walk $W_{e_t}$ in $F$ (or by
the trivial zero-edge walk at the shared representative vertex if $r=0$, which
lies in $V(F)$ as the endpoint of $A_0(s_i)$ and has length $0$ because every
center representative is a private terminal leaf). Because consecutive links
share a center point and hence the same representative vertex in $G$,
concatenating $W_{e_1},\dots,W_{e_r}$ yields a walk $W_{\mathrm{span}}$ in $F$
between the representatives of $\alpha_i$ and $\beta_i$. Because each link $e_t$ has abstract length $\ell(W_{e_t})$ and walk
concatenation does not exceed the sum of component lengths,
$\ell(W_{\mathrm{span}})\le \sum_{t=1}^r \ell(W_{e_t})=\dist(\alpha_i,\beta_i)$.
Concatenating $A_0(s_i)$, $W_{\mathrm{span}}$, and the reverse of $A_0(t_i)$
produces an $s_i$--$t_i$ walk $W_i$ in $F$ whose length satisfies, by
\Cref{lem:arms},
\begin{equation*}
  \ell(W_i) \le \ell(A_0(s_i)) + \ell(W_{\mathrm{span}}) + \ell(A_0(t_i))
  \le \bigl(U_i + u(\alpha_i)\bigr) + \dist(\alpha_i,\beta_i)
      + \bigl(U_i + u(\beta_i)\bigr)
  = 2U_i + d^+(\alpha_i,\beta_i).
\end{equation*}
By \Cref{thm:tree} and \Cref{lem:grid},
$d^+(\alpha_i,\beta_i)\le (22+40\log N)W_{T_i}$ and $W_{T_i}\le 8U_i$. By
\Cref{lem:centers} and $2h\le 2^H$, we have
$N < 6h = 3\cdot 2h \le 3\cdot 2^H < 2^{H+2}$, so $\log N < H+2$. Combining with
$U_i\le 2D_i$ (\Cref{lem:retained}) and $H\ge 1$ gives
\begin{align*}
  \ell(P_i) \le \ell(W_i)
  &\le \bigl(2 + 8(22 + 40(H+2))\bigr) U_i\\
  &= (818 + 320 H) U_i \le 1138 H \cdot 2D_i = 2276 H D_i.
\end{align*}
Thus every request satisfies $\ell(P_i)\le 2276 H D_i$ (at most $O(\log h)\,D_i$),
which preserves $D_i=0$ exactly, while $b(\bigcup_{i=1}^h P_i)\le 216 H B$ (at
most $O(\log h)\,B$). Undoing \Cref{lem:node-reduction} preserves the union buying
price, every path length, and containment in the positive-flow support. Weighting
$\ell(P_i)\le 2276 H D_i$ by $\delta_i>0$, summing over $i\in[h]$, and adding the
buying bound gives total cost at most $2276 H(B+R)$.

Let $L_{\mathrm{paths}}$ be the total number of vertex occurrences in
$\mathcal P_1^+,\dots,\mathcal P_h^+$ (at most $O(h|V||E|)$ after
\Cref{lem:lp-solution}). Sorting each list, finding $U_i$ and $Q_i$, and scanning
retained paths over at most $J\le H$ levels to build $M_r$ and $W_{r,v}$ uses
$O(H L_{\mathrm{paths}} + L_{\mathrm{paths}}\log(2L_{\mathrm{paths}}))$
operations summing only input weights, lengths, and prices. Computing $B$ and
$\tau_j=4^j B/h$ uses $4^j\le 4^J\le 8h$, adding $O(\log h)$ bits. Center
selection sorts at most $2hJ$ rows and checks $\sum_{v\in A_r} x_v<1/4$ using sums
of input openings. Greedy set cover runs at most $|V|$ iterations, comparing
$b_v/d_v$ and $b_w/d_w$ via exact cross-multiplication $b_v d_w\le b_w d_v$ with
integers $1\le d_v,d_w\le 2hJ$, adding $O(\log(2hJ))$ bits.

The priced tree family has $N<6h$ points and at most $2hJ=O(h\log h)$
occurrences. By \Cref{lem:grid}, rounded labels take strongly polynomial time and
add at most $6h$ bits. By \Cref{thm:tree}, the spanner runs in strongly polynomial
time on numbers of polynomial bit length. Adding each selected link's realizing
walk (at most two arms of at most $2|V|$ vertices each plus $Q_i$ of at most $|V|$
vertices) to $F$ and running Dijkstra's algorithm per request in $F$ uses
polynomially many additions and comparisons of input lengths.
\end{proof}

\section{A tight integrality gap for edge costs}\label{sec:tight-lower}
We show that the $O(\log h)$ bound on the integrality gap from
\Cref{thm:approximation} is tight, even when only edges carry buying prices and
lengths and all requests share a common sink. The node-cost construction in
\Cref{sec:node-lower} relies on vertex buying prices and does not apply to
edge-only instances. Here all edges of positive buying price lie on a single
path, and length restrictions force every integral route either to pay its weight
in rental or to buy an aligned dyadic witness interval on that path. As in
\Cref{sec:prelim}, $\LP$ and $\OPT$ denote the undirected fractional and integral
optima.

\subsection{The bidirected rooted cost-distance LP}\label{sec:rooted-lp}
We first state the rooted relaxation of Chekuri, Khanna, and
Naor~\cite[Sections~1--2]{CKN01} and compare it with our undirected LP.

Consider an \emph{undirected} edge-cost instance $G=(V,E)$ with a common sink
(root) $r\in V$, sources $s_1,\dots,s_h\in V$ with positive demands $\delta_i>0$,
nonnegative edge buying prices $b_e\ge 0$, nonnegative edge lengths $\ell_e\ge 0$,
and zero node prices and lengths. Replace each edge $e=uv\in E$ by two opposite
directed arcs $a=(u,v)$ and $\bar a=(v,u)$ with $b_a=b_{\bar a}=b_e$ and
$\ell_a=\ell_{\bar a}=\ell_e$, and let $\mathcal A$ be this symmetric bidirected
arc set. For each $i\in[h]$, let $\mathcal Q_i$ be the set of simple directed
$r$--$s_i$ paths in $(V,\mathcal A)$.

The \emph{bidirected rooted cost-distance LP} assigns an opening variable
$X_a\ge 0$ to each arc $a\in\mathcal A$ and a flow variable $g_{iP}\ge 0$ to each
$i\in[h]$ and $P\in\mathcal Q_i$, solving
\begin{align}
  \min\quad &\sum_{a\in\mathcal A} b_a X_a
             + \sum_{i=1}^h \delta_i \sum_{P\in\mathcal Q_i} \ell(P)\,g_{iP}
             \notag\\
  \text{s.t.}\quad
            &\sum_{P\in\mathcal Q_i} g_{iP} = 1 &&(i\in[h]),
            \label{eq:rooted-lp}\\
            &\sum_{P\in\mathcal Q_i:\, a\in P} g_{iP} \le X_a
            &&(i\in[h],\ a\in\mathcal A), \notag\\
            &X_a \ge 0,\quad g_{iP}\ge 0
            &&(i\in[h],\ a\in\mathcal A,\ P\in\mathcal Q_i). \notag
\end{align}
Let $\LP_{\mathrm{root}}$ be the optimal value of \eqref{eq:rooted-lp}, and let
$\OPT_{\mathrm{root}}$ be the minimum cost of an integral solution to
\eqref{eq:rooted-lp} ($X_a,g_{iP}\in\{0,1\}$). This formulation is a symmetric
bidirected relaxation of an \emph{undirected} single-sink graph and should not be
confused with general asymmetric directed graphs.

\begin{lemma}[Comparison between the undirected and bidirected rooted LPs]
\label{lem:rooted-compare}
For every undirected edge-cost instance with a common sink $r$, we have
$\OPT_{\mathrm{root}}=\OPT$ and $\LP\le\LP_{\mathrm{root}}\le\OPT$. Moreover,
solving the undirected natural LP (\Cref{def:natural-lp}) and rounding it via
\Cref{thm:rounding} yields a deterministic strongly polynomial rooted
out-arborescence of cost at most $O(\log h)\,\LP_{\mathrm{root}}$.
\end{lemma}
\begin{proof}
We first verify $\OPT_{\mathrm{root}}=\OPT$. Given any integral solution $(X,g)$
of \eqref{eq:rooted-lp}, forgetting arc directions turns each directed $r$--$s_i$
path into an undirected $s_i$--$r$ path of the same length, and every underlying
undirected edge $e$ with opposite arcs $a,\bar a$ is paid at most once in the
undirected union, whereas the rooted solution pays
$b_e(X_a+X_{\bar a})\ge b_e\max\{X_a,X_{\bar a}\}$. Hence
$\OPT\le\OPT_{\mathrm{root}}$.

For the reverse inequality $\OPT_{\mathrm{root}}\le\OPT$, take an optimal
undirected integral routing $\{P_i\}_{i=1}^h$ and let $F=\bigcup_{i=1}^h P_i$ be
its bought subgraph. Compute a shortest-path tree $T$ from $r$ in $F$ under edge
lengths $\ell_e$, breaking distance ties by fewest edges so predecessor choices
remain acyclic even when zero-length edges exist. Orient every edge of $T$ away
from $r$, set $X_a=1$ on oriented arcs of $T$ (and $0$ elsewhere), and send one
unit along the unique directed $r$--$s_i$ path in $T$ for each $i\in[h]$. Dropping
$F\setminus T$ cannot increase buying cost, and $T$ preserves all $r$--$s_i$
shortest-path lengths in $F$, so this integral rooted solution (an
out-arborescence) costs at most $\OPT$. Thus $\OPT_{\mathrm{root}}=\OPT$, and
therefore $\LP_{\mathrm{root}}\le\OPT_{\mathrm{root}}=\OPT$.

Next we prove $\LP\le\LP_{\mathrm{root}}$. Let $(X,g)$ be any feasible solution of
\eqref{eq:rooted-lp}. For each edge $e\in E$ with opposite arcs
$a,\bar a\in\mathcal A$, set $x_e:=\min\{1,X_a+X_{\bar a}\}$ and map each directed
simple path $P\in\mathcal Q_i$ to its underlying undirected simple $s_i$--$r$ path
with weight $g_{iP}$. Because a simple path uses $e$ at most once,
\begin{equation*}
  f_i(e) = \sum_{P\in\mathcal Q_i:\, a\in P} g_{iP}
           + \sum_{P\in\mathcal Q_i:\, \bar a\in P} g_{iP}
  \le \min\{1, X_a + X_{\bar a}\} = x_e.
\end{equation*}
Thus $(x,f)$ is feasible for \Cref{def:natural-lp}, its buying cost satisfies
$\sum_{e\in E} b_e x_e\le \sum_{e\in E} b_e(X_a+X_{\bar a})=\sum_{a\in\mathcal A}
b_a X_a$, and its rental cost is unchanged, giving $\LP\le\LP_{\mathrm{root}}$.

Finally, solving the undirected natural LP (\Cref{def:natural-lp}) via
\Cref{lem:lp-solution} and rounding it with \Cref{thm:rounding} produces in
deterministic strongly polynomial time an undirected routing of cost at most
$2276 H\,\LP\le 2276 H\,\LP_{\mathrm{root}}$ (by \Cref{sec:complete-rounding}),
hence at most $O(\log h)\,\LP_{\mathrm{root}}$. Orienting a shortest-path tree
from $r$ in the resulting bought subgraph as above yields a rooted
out-arborescence with the same cost bound.
\end{proof}

In our construction below, every positive-price edge is traversed in only one
direction by all reversed fractional paths, so our fractional solution is feasible
for \eqref{eq:rooted-lp}. Because $\LP\le\LP_{\mathrm{root}}$, any lower bound on
$\OPT/\LP_{\mathrm{root}}$ automatically gives the same lower bound on $\OPT/\LP$,
proving both claims of \Cref{thm:tight-gap}.

\subsection{The dyadic path construction}\label{sec:dyadic-construction}
Our construction combines alternating attachments inspired by Chuzhoy, Gupta,
Naor, and Sinha~\cite[Section~3]{CGNS08} with a single paid path as in Gupta's
priority Steiner tree gap~\cite[Section~1.2]{GD08}. Rather than letting $p$
fractional choices force subdivision into $2p$ parts at the next level, we double
the number of blocks independently of $p$ and charge overlaps across levels using
aligned dyadic intervals.

\begin{reptheorem}[Matching edge-only and rooted LP integrality gap]{thm:tight-gap}
\stmtTightGap
\end{reptheorem}

More precisely, for every $h\ge 2$ the construction below yields an instance with
$O(h\log^2 h)$ vertices and edges in which all edges of positive buying price
form a single path, achieving an $\Omega(\log h)$ integrality gap for both LPs.
When $h=2^m-1$ for an integer $m\ge 2$, the same instance gives an integrality
gap of at least $(\frac{1}{4}-o(1))\log h$ for both LPs.

\begin{proof}[Proof of \Cref{thm:tight-gap}]
Fix an integer $m\ge 2$, let $T:=2^m$, let $q\ge 2$ be an integer, and let
$p\ge 1$ be a power of two.

Start with a \emph{main path} on $pT+1$ vertices labeled $0,1,\dots,pT$, where
each edge $\{x,x+1\}$ ($0\le x<pT$) has buying price $1$ and length $0$. Add a
common sink (root) $r$. Every vertex has buying price $0$ and length $0$, and
every edge off the main path, called a \emph{connector}, has buying price $0$.

For each level $j\in\{0,1,\dots,m-1\}$, define the half-cell size $t_j$, connector
length $W_j$, and demand $\delta_j$ by
\begin{equation*}
  t_j := \frac{T}{2^{j+1}} = 2^{m-j-1}, \qquad
  W_j := q^j, \qquad
  \delta_j := \frac{t_j}{q W_j}.
\end{equation*}
Each $t_j$ is a positive power of two, and $\delta_j$ ensures that traversing any
connector from a later level ($j'\ge j+1$) incurs rental at least
$\delta_j W_{j+1}=t_j$.

At level $j$, partition the $pT=2^j\cdot(2pt_j)$ edges of the main path into $2^j$
consecutive \emph{blocks} of $2pt_j$ edges each. Subdivide each block into $p$
consecutive \emph{cells} of $2t_j$ edges each. The $k$-th cell ($0\le k<2^j p$)
spans $[2kt_j,(2k+2)t_j]$ with \emph{left endpoint} $2kt_j$, \emph{midpoint}
$(2k+1)t_j$, and \emph{right endpoint} $(2k+2)t_j$. Create one new source vertex
for each level-$j$ block with demand $\delta_j$ to $r$, and join it by a connector
of length $W_j$ to all $p$ cell midpoints in its block. Also join the left
endpoint of every level-$j$ cell to $r$ by a connector of length $W_j$. Whenever
multiple levels join the same path vertex to $r$, keep only the shortest connector
(from the smallest level $j'$, of length $W_{j'}\le W_j$). \Cref{fig:cell} shows
one level-$j$ cell.

\begin{figure}[ht!]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small},
  dot/.style={circle,inner sep=1.9pt,fill=black},line cap=round]
  \draw[Gray,thick] (-1.2,0)--(9.2,0);
  \draw[ForestGreen,very thick] (0,0)--(4,0);
  \draw[MidnightBlue,very thick] (4,0)--(8,0);
  \draw[ForestGreen,thick] (0,0)--(0,1.05) (4,0)--(4,1.05);
  \draw[Gray,dashed] (4,1.05)--(8.8,1.05);
  \node[above] at (8.8,1.05) {other cells in block};
  \node[dot,label=above:{$r$}] at (0,1.05) {};
  \node[dot,label=above:{source of this block}] at (4,1.05) {};
  \node[dot,label=below:{left endpoint $2k t_j$}] at (0,0) {};
  \node[dot,label=below:{midpoint $(2k+1)t_j$}] at (4,0) {};
  \node[dot,label=below:{right endpoint $(2k+2)t_j$}] at (8,0) {};
  \node[ForestGreen,right] at (0,.55) {$\le W_j$};
  \node[ForestGreen,left] at (4,.55) {$W_j$};
  \draw[<->,Gray] (0,-.8)--node[below]{$t_j$ paid edges}(4,-.8);
  \draw[<->,Gray] (4,-.8)--node[below]{$t_j$ paid edges}(8,-.8);
\end{tikzpicture}
\caption{A level-$j$ cell. Each fractional path enters at the midpoint, traverses
the left half-cell of $t_j$ paid edges, and exits to $r$ at the left endpoint. Any
simple integral path avoiding connectors longer than $W_j$ must buy all $t_j$
edges of either the left or right half-cell.}
\label{fig:cell}
\end{figure}

The number of requests is $h=\sum_{j=0}^{m-1} 2^j=2^m-1=T-1$. The graph has
$pT+h+2=O(pT)$ vertices, $pT$ paid edges, $ph$ source connectors, and at most
$pT+1$ root connectors.

In \eqref{eq:rooted-lp}, open every rightward paid arc $(x,x+1)$ ($0\le x<pT$) to
$X_{(x,x+1)}:=1/p$, open every leftward paid arc $(x+1,x)$ to $0$, and open every
connector arc to $1$ (connectors have buying price $0$). For each level-$j$ source
$s$, send $1/p$ units of flow from $r$ to $s$ through each of the $p$ cells in
$s$'s block by taking the root connector from $r$ to the cell's left endpoint
$2kt_j$ (length at most $W_j$), moving rightward along the $t_j$ paid arcs of
$[2kt_j,(2k+1)t_j]$ (length $0$), and taking the source connector from the
midpoint $(2k+1)t_j$ to $s$ (length $W_j$).

For any fixed source $s$, the $p$ left half-cells in its block are pairwise
disjoint, so its $p$ routes are pairwise arc-disjoint. Every rightward paid arc
therefore carries at most $1/p$ units of flow from $s$ and every connector arc
carries at most $1/p\le 1$, satisfying \eqref{eq:rooted-lp}. The fractional buying
cost is $B=pT\cdot(1/p)=T$. Each level-$j$ fractional route has length at most
$2W_j$, so the fractional rental cost satisfies
\begin{equation*}
  R \le \sum_{j=0}^{m-1} 2^j \delta_j \cdot 2W_j
  = \sum_{j=0}^{m-1} 2^j \cdot \frac{T/2^{j+1}}{q W_j} \cdot 2W_j
  = \frac{mT}{q}.
\end{equation*}
By \Cref{lem:rooted-compare},
\begin{equation}\label{eq:gap-lp}
  \LP \le \LP_{\mathrm{root}} \le T\left(1 + \frac{m}{q}\right).
\end{equation}

Consider any integral undirected routing $\{P_i\}_{i=1}^h$ of buying cost $B'$ and
rental cost $R'$. Give every level-$j$ request \emph{weight} $t_j$, so total
request weight is $\sum_{j=0}^{m-1} 2^j t_j = \sum_{j=0}^{m-1} T/2 = mT/2$.

Fix a level-$j$ request $(s,r)$ and call a connector \emph{available} for level
$j$ if its length is at most $W_j$.
\begin{itemize}
  \item \emph{Case 1 (long connector used).} If $P$ uses a connector of length
  strictly greater than $W_j$, that connector has length at least
  $W_{j+1}=qW_j$, so this request's rental is at least $\delta_j q W_j = t_j$.
  Charge its weight $t_j$ directly to its own rental.
  \item \emph{Case 2 (only available connectors used).} Suppose every connector on
  $P$ has length at most $W_j$. The first edge of $P$ leaves $s$ and enters the
  main path at a cell midpoint $x_0=(2k+1)t_j$ in $s$'s block, an odd multiple of
  $t_j$. Inspect every available connector touching the closed cell
  $[2kt_j,(2k+2)t_j]$.
  \begin{enumerate}[label=(\roman*),leftmargin=1.8em]
    \item Every source connector from level $j'<j$ meets an odd multiple of
    $t_{j'}=2^{j-j'}t_j$, which is an even multiple of $t_j$.
    \item Every root connector of length at most $W_j$ comes from level
    $j'\le j$ and meets a multiple of $2t_{j'}=2^{j-j'+1}t_j$, also an even
    multiple of $t_j$.
    \item Every level-$j$ source connector meets a unique level-$j$ midpoint, and
    at $x_0$ the only one is the edge back to $s$ that $P$ just traversed.
  \end{enumerate}
  No interior vertex of $(2kt_j,x_0)$ or $(x_0,(2k+2)t_j)$ is a multiple of $t_j$,
  so no available connector touches either open half-cell and no other available
  connector touches $x_0$. Because $P$ is a simple path to $r$, it cannot return
  immediately to $s$ and must stay on the main path until reaching $2kt_j$ or
  $(2k+2)t_j$, buying all $t_j$ paid edges of $[2kt_j,x_0]$ or $[x_0,(2k+2)t_j]$.
  Designate one such bought half-cell as this request's \emph{witness interval}.
\end{itemize}

Identify each interval $[a,b]$ with its set of $b-a$ main-path edges, and let
$\mathcal W$ be the collection of witness intervals from Case~2. Each level-$j$
witness interval has power-of-two length $t_j=2^{m-j-1}$ between consecutive
multiples of $t_j$, so it is an \emph{aligned dyadic interval}. Two aligned dyadic
intervals are either edge-disjoint or nested. Let $\mathcal W_{\max}\subseteq\mathcal W$
be the inclusion-maximal witness intervals. They are pairwise edge-disjoint and
composed of bought edges, so
\begin{equation}\label{eq:max-witness-buy}
  \sum_{I\in\mathcal W_{\max}} |I| \le B'.
\end{equation}

Fix $I\in\mathcal W_{\max}$ of length $L:=|I|$ (a power of two). Every witness
$I'\in\mathcal W$ contained in $I$ comes from a level $j$ with $t_j=|I'|\le L$.
Because $p$ is a power of two, every level-$j$ block is also an aligned dyadic
interval of length $2pt_j$. If $L\le 2pt_j$, then $I$ lies in one level-$j$ block
and meets at most $1$ level-$j$ request. If $L>2pt_j$, then $I$ splits into
$L/(2pt_j)$ level-$j$ blocks and meets at most $L/(2pt_j)$ level-$j$ requests.
Since each block has one request, level $j$ contributes at most
$\max\{1,L/(2pt_j)\}\le 1+L/(2pt_j)$ witnesses inside $I$, of combined weight at
most $t_j+L/(2p)$. Summing over all $j\in\{0,\dots,m-1\}$ with $t_j\le L$ (whose
distinct powers of two sum to less than $2L$, with at most $m$ terms) bounds the
total weight of witnesses inside $I$ by
\begin{equation*}
  \sum_{j:\, t_j\le L} \left(t_j + \frac{L}{2p}\right)
  \le \left(2 + \frac{m}{2p}\right)L.
\end{equation*}

Every Case~2 witness lies in some $I\in\mathcal W_{\max}$ and every Case~1 request
is charged to its rental. Summing over all requests and applying
\eqref{eq:max-witness-buy} gives
\begin{equation}\label{eq:gapcharge}
  \frac{mT}{2} = \sum_{j=0}^{m-1} 2^j t_j
  \le \left(2 + \frac{m}{2p}\right) \sum_{I\in\mathcal W_{\max}} |I| + R'
  \le \left(2 + \frac{m}{2p}\right) B' + R'.
\end{equation}
Since $2+m/(2p)\ge 1$, the right-hand side is at most $(2+m/(2p))(B'+R')$, giving
\begin{equation}\label{eq:gap-opt}
  \OPT \ge \frac{mT}{4 + m/p}.
\end{equation}

Set $q:=m^2$ and let $p$ be the smallest power of two at least $m^2$ (so
$m^2\le p<2m^2$). Dividing \eqref{eq:gap-opt} by \eqref{eq:gap-lp} with
$m=\log(h+1)$ gives
\begin{equation*}
  \frac{\OPT}{\LP} \ge \frac{\OPT}{\LP_{\mathrm{root}}}
  \ge \frac{m}{(4 + m/p)(1 + m/q)}
  \ge \frac{\log(h+1)}{(4 + 1/m)(1 + 1/m)}
  = \left(\frac{1}{4} - o(1)\right)\log(h+1).
\end{equation*}
The graph has $O(pT)=O(m^2 h)=O(h\log^2 h)$ vertices and edges, and all numbers
have $O(m\log m)$ bits.

For an arbitrary integer $h\ge 3$, set $m:=\lfloor\log(h+1)\rfloor\ge 2$, build
the instance above on $h_0:=2^m-1$ requests, and add $h-h_0$ extra sources joined
to $r$ by free zero-length pendant edges. None of $\LP$, $\LP_{\mathrm{root}}$,
and $\OPT$ changes, while $m\ge\frac{1}{2}\log(h+1)$ yields
$\OPT/\LP_{\mathrm{root}}=\Omega(\log h)$ on $O(h\log^2 h)$ vertices and edges.
For $h=2$, take a two-edge star rooted at $r$ with two sources $s_1,s_2$ joined to
$r$ by unit-price, zero-length edges (so the paid edges form the single path
$s_1$--$r$--$s_2$) and unit demands. Every feasible solution opens both edges to
$1$, giving $\OPT=\LP=\LP_{\mathrm{root}}=2$ and
$\OPT/\LP=\OPT/\LP_{\mathrm{root}}=1=\log 2$.
\end{proof}

We close with two observations. First, if one needs only the asymptotic
$\Omega(\log h)$ gap rather than the constant $1/4$, one can give buying price $1$
to every edge of the graph, connectors and padding edges included. In the
fractional solution for the $h_0=2^m-1$ original requests, opening only the used
root-to-path orientation of each root connector and the used path-to-source
orientation of each source connector to $1/p$ (at most $2ph_0$ arcs in total,
leaving reverse connector arcs at $0$) and opening only the root-to-source arc of
each of the $h-h_0<T$ padding pendant edges to $1$ remains feasible in
\eqref{eq:rooted-lp}, adds at most $2h_0+(h-h_0)<3T$ to the fractional buying
cost, and cannot decrease $\OPT$ (for $h=2$, the two-edge star already has unit
edge prices). Second, the $\Omega(\log h)$ buying loss of
\Cref{thm:rounding} persists even if every request is allowed an arbitrary
polynomial length stretch $s(h)\ge 1$ relative to $D_i$. Choosing $q>2s(h)$ in the
proof above forces every path within $s(h)D_i\le 2s(h)W_j<qW_j$ to avoid
connectors longer than $W_j$, putting every request into Case~2 and forcing buying
cost at least $mT/(4+m/p)$ against fractional buying cost $T$. We emphasize that
\Cref{thm:tight-gap} bounds the integrality gap of the natural LP and implies no
computational approximation hardness for the edge-only problem.

\section{Applications}\label{sec:applications}
Because \Cref{thm:rounding} bounds total buying cost and every individual path
length simultaneously, it yields deterministic $O(\log h)$-approximations for
prescribed length budgets, priority Steiner problems, finite affine menus, integer
cables, and exact-oracle concave or subadditive cost functions. Throughout this
section, let $C_0:=2276$ denote the explicit universal constant from
\Cref{sec:complete-rounding}, so \Cref{thm:rounding} guarantees buying cost at
most $C_0 H B$, per-request lengths at most $C_0 H D_i$, and total cost at most
$C_0 H\,\OPT$, where $H=\lceil\log(2h)\rceil=O(\log h)$.

\subsection{Prescribed length and hop bounds}
Suppose each request $i\in[h]$ has a nonnegative rational length budget $d_i\ge 0$,
and we seek a subgraph of minimum buying price supporting an $s_i$--$t_i$ path
$P_i$ with $\ell(P_i)\le d_i$ for every $i\in[h]$. Let $\OPT_{\mathrm{len}}$ be
the minimum integral buying cost, and let $\LP_{\mathrm{len}}$ be the minimum of
$B=\sum_v b_v x_v$ over solutions $(x,f)$ of \Cref{def:natural-lp} satisfying
$D_i\le d_i$ for all $i\in[h]$.

\begin{corollary}[Prescribed length and hop bounds]\label{cor:length-bounds}
A deterministic polynomial-time algorithm constructs simple $s_i$--$t_i$ paths
$P_1,\dots,P_h$ with total buying price at most $O(\log h)\,\LP_{\mathrm{len}}$
(hence at most $O(\log h)\,\OPT_{\mathrm{len}}$) and individual lengths
$\ell(P_i)$ at most $O(\log h)\,d_i$ for every $i\in[h]$, preserving every zero
budget ($d_i=0$ or $\LP_{\mathrm{len}}=0$) exactly. When all requests share a
common root $r$, the output can be returned as a Steiner tree rooted at $r$ with
the same bounds.
\end{corollary}
\begin{proof}
Apply \Cref{lem:node-reduction} and add the $h$ linear constraints
$\sum_{v\in V} \ell_v y_i(v)\le d_i$ ($i\in[h]$) to the compact LP of
\Cref{lem:lp-solution}. Because lengths now enter the constraint matrix, standard
rational linear programming solves this LP in ordinary polynomial time, yielding a
compact rational optimum of buying cost $\LP_{\mathrm{len}}\le\OPT_{\mathrm{len}}$
and per-request lengths $D_i\le d_i$. Applying flow decomposition
(\Cref{lem:lp-solution}) and \Cref{thm:rounding} yields simple paths
$P_1,\dots,P_h$ with $b(\bigcup_{i=1}^h P_i)\le C_0 H\,\LP_{\mathrm{len}}$ and
$\ell(P_i)\le C_0 H D_i\le C_0 H d_i$ for all $i\in[h]$, preserving every zero
budget exactly.

When all requests share a root $r$, compute a shortest-path tree from $r$ in the
bought subgraph (charging $\ell_r$ once and each later vertex on entry, breaking
distance ties by fewest edges) and prune branches with no terminal. Pruning does
not increase buying cost and preserves every root-to-terminal distance.
\end{proof}

Setting $\ell_e=1$ on all edges and $\ell_v=0$ on all vertices gives the same
polynomial-time $O(\log h)$ bicriteria bound for hop-constrained Steiner forest
and Steiner tree.

\subsection{Priority Steiner tree and forest}\label{sec:priority}
In undirected priority network design, each resource $r\in V\cup E$ has a
nonnegative rational buying price $b_r\ge 0$ and a \emph{release level}
$\relevel(r)$, and each request $i\in[h]$ has a \emph{deadline} $\deadline(i)$,
drawn from a totally ordered set (such as the rationals). Resource $r$ is
\emph{eligible} for request $i$ if $\relevel(r)\le\deadline(i)$, and a simple
$s_i$--$t_i$ path $P_i$ is \emph{eligible} if all of its vertices and edges are
eligible for request $i$. The goal is to buy a subgraph (or forest, or tree for a
common root) of minimum buying price containing an eligible $s_i$--$t_i$ path for
each $i\in[h]$.

The natural priority LP minimizes $B=\sum_r b_r x_r$ subject to \eqref{eq:lp}
restricted to eligible paths $\mathcal P_i^{\mathrm{elig}}$ for every $i\in[h]$.
In the edge-only setting with all node buying prices and node release levels equal
to $0$, the max-flow min-cut theorem implies that this eligible-flow LP has the
same feasible opening vectors $x\in[0,1]^E$ (and hence the same optimal value) as
the standard edge priority cut LP requiring
$\sum_{e\in\delta(U):\,\relevel(e)\le\deadline(i)} x_e\ge 1$ for every $s_i$--$t_i$
cut $U$ (see \cite[Section~1.2]{GD08}).

\begin{theorem}[Priority Steiner tree and forest]\label{thm:priority}
There is a deterministic strongly polynomial $O(\log h)$-approximation algorithm
for undirected priority Steiner tree and priority Steiner forest with buying
prices on vertices, edges, or both, respecting all priority deadlines exactly. The
integrality gap of the natural priority LP is $\Theta(\log h)$, even for a common
root and unit buying prices on all edges.
\end{theorem}
\begin{proof}
We prove the strongly polynomial upper bound first and the matching integrality
gap second.

Sort and compress the distinct values appearing in
$\{\relevel(r) : r\in V\cup E\}\cup\{\deadline(i) : i\in[h]\}$ into consecutive
integers $\{1,2,\dots,L\}$ with $L\le |V|+|E|+h$. Apply \Cref{lem:node-reduction}
so all buying prices and release levels sit on vertices of $G'=(V',E')$ (each
subdivision vertex $v_e$ inherits $\relevel(e)$), and give every private terminal
leaf release level $0$. Check upfront that each $s'_i$ and $t'_i$ are connected in
the subgraph induced by $\{v\in V' : \relevel(v)\le\deadline(i)\}$.

Take the compact $\{0,1,-1\}$ LP of \Cref{lem:lp-solution} on $G'$ (with zero
lengths in the objective) and delete the variables $y_i(v)$ and incident transit
arcs of commodity $i$ for every $v\in V'$ with $\relevel(v)>\deadline(i)$. The
constraint matrix retains entries in $\{0,1,-1\}$ and right-hand sides in
$\{0,1\}$, with buying prices appearing only in the objective. By Tardos's
algorithm~\cite{Tar86} and flow decomposition (\Cref{lem:lp-solution}) on each
commodity's eligible subgraph, we compute in deterministic strongly polynomial
time an optimal rational solution $(x,f)$ of buying cost $\LP$ supported solely on
eligible simple paths.

Define the integer base $K := 1 + C_0 H |V'|$. Assign artificial length $0$ to
every private terminal leaf and $\ell_v := K^{\relevel(v)}$ to every other vertex
$v\in V'$. Because $1\le\relevel(v)\le L\le |V|+|E|+h$ and $K=O(H|V'|)$, each
artificial length is a positive integer of $O(L\log(h|V'|))$ bits, polynomial in
$|V|+|E|+h$ and independent of the buying prices. Every eligible simple path
$P\in\mathcal P_i^{\mathrm{elig}}$ visits at most $|V'|$ vertices, each of release
level at most $\deadline(i)$, so $\ell(P)\le |V'|K^{\deadline(i)}$ and averaging
over $f_i$ gives $D_i\le |V'|K^{\deadline(i)}$.

Run \Cref{thm:rounding} on $(x,f)$ with these artificial lengths. By the explicit
bounds in \Cref{sec:complete-rounding}, the returned paths $P_1,\dots,P_h$ have
buying cost at most $C_0 H\,\LP$, and every request $i\in[h]$ satisfies
\begin{equation*}
  \ell(P_i) \le C_0 H D_i \le C_0 H |V'| K^{\deadline(i)}
  < K\cdot K^{\deadline(i)} = K^{\deadline(i)+1}.
\end{equation*}
Every vertex $v\in V'$ with $\relevel(v)\ge\deadline(i)+1$ has
$\ell_v\ge K^{\deadline(i)+1}$, so $P_i$ contains no ineligible vertex. Undoing
\Cref{lem:node-reduction} gives a bought subgraph $F=(V(F),E(F))\subseteq G$ of
buying cost at most $C_0 H\,\LP$ containing an eligible path for every request.

To extract a priority Steiner forest (or tree when all requests share a root),
give each edge $e=uv\in E(F)$ effective release level
$\widetilde{\relevel}(e):=\max\{\relevel(e),\relevel(u),\relevel(v)\}$ and run
Kruskal's algorithm on $F$ in nondecreasing order of $\widetilde{\relevel}(e)$,
producing a spanning forest $T_{\mathrm{K}}$. For any deadline $d$, let
$E_{\le d}:=\{e\in E(F) : \widetilde{\relevel}(e)\le d\}$. Every eligible path in
$F$ for deadline $d$ uses only edges in $E_{\le d}$. By Kruskal's algorithm, the
edges of $T_{\mathrm{K}}\cap E_{\le d}$ span the exact connected components of
$(V(F),E_{\le d})$. Every edge $e=uv\in E_{\le d}$ has
$\relevel(e),\relevel(u),\relevel(v)\le d$, so every request $(s_i,t_i)$ with
$s_i\neq t_i$ stays connected in $T_{\mathrm{K}}$ by a unique eligible simple path
(and any request with $s_i=t_i$ retains its eligible vertex $s_i$). Pruning
vertices and edges of $T_{\mathrm{K}}$ not lying on any request's path cannot
increase buying cost and returns a single tree in the common-root case. Every step
runs in deterministic strongly polynomial time.

For the lower bound, use the dyadic graph from the proof of
\Cref{thm:tight-gap} with $m\ge 2$,
$T=2^m$, $h_0=2^m-1$, and $p$ the smallest power of two at least $m^2$. Set all
node buying prices and all node release levels to $0$. Give every edge (both
main-path edges and connectors) buying price $1$. Assign release level $0$ to
every main-path edge, release level $j$ to every connector of length $W_j$
(retaining the earliest level $j'\le j$ when root connectors coincide), and
deadline $j$ to every level-$j$ request.

In the fractional solution of \Cref{thm:tight-gap}, every level-$j$ route uses
only main-path edges (release level $0$), source connectors of release level $j$,
and root connectors of release level at most $j$, so every route is eligible. Each
request's $p$ routes use $p$ distinct source connectors, $p$ disjoint left
half-cells, and $p$ distinct root connectors, so opening every edge to $1/p$ is
feasible for the priority LP. There are $pT$ main-path edges and at most $2ph_0$
connectors, giving
\begin{equation*}
  \LP \le pT\cdot\frac{1}{p} + 2ph_0\cdot\frac{1}{p} = T + 2h_0 < 3T.
\end{equation*}
In any integral solution of buying cost $B'$, every level-$j$ path avoids all
connectors of release level strictly above $j$, so every request falls into Case~2
of the proof of \Cref{thm:tight-gap} (with $R'=0$) and buys a half-cell witness of
$t_j$ main-path edges. By \eqref{eq:gapcharge},
$mT/2\le (2+m/(2p))B'$, so $\OPT\ge mT/(4+m/p)$ and
$\OPT/\LP\ge \frac{m}{3(4+m/p)}=(\frac{1}{12}-o(1))\log(h_0+1)$.

For an arbitrary integer $h\ge 3$, set $m:=\lfloor\log(h+1)\rfloor\ge 2$ (so
$h_0=2^m-1\le h<2T$) and add $h-h_0<T$ extra sources of node buying price $0$ and
node release level $0$, joined to $r$ by unit-price edges of release level $0$
with deadline $0$. Opening these pendant edges to $1$ keeps $\LP<4T$ and cannot
decrease $\OPT$, giving $\OPT/\LP=\Omega(\log h)$. For $h=2$, take a two-edge star
rooted at $r$ with two sources $s_1,s_2$ joined to $r$ by unit-price edges of
release level $0$, all node prices and release levels $0$, and deadlines $0$. Every
feasible solution opens both edges to $1$, giving $\OPT=\LP=2$ and
$\OPT/\LP=1=\log 2$.
\end{proof}

\subsection{Menus, cables, and oracle cost functions}\label{sec:tariffs}
We now extend the deterministic $O(\log h)$-approximation to general
traffic-dependent cost functions. Let $D:=\sum_{i=1}^h \delta_i$ be the total
demand. Given an integral routing $\{P_i\}_{i=1}^h$, the \emph{load} on resource
$r\in V\cup E$ is $Z_r:=\sum_{i\in[h]:\, r\in P_i}\delta_i\in[0,D]$. Each resource
$r$ has a nondecreasing real-valued cost function
$C_r\colon [0,D]\to\mathbb R_{\ge 0}$ with $C_r(0)=0$, and the integral objective
is $\sum_{r\in V\cup E} C_r(Z_r)$.

We consider three representations on vertices and edges.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
  \item In the \emph{finite affine menu} model, each resource $r\in V\cup E$ has a
  finite nonempty list $\mathcal M_r$ of options
  $(b_{ra},\ell_{ra})\in\mathbb Q_{\ge 0}^2$, with $C_r(0)=0$ and
  $C_r(u)=\min_{a\in\mathcal M_r}(b_{ra}+\ell_{ra}u)$ for $u>0$.
  \item In the \emph{integer cable} model, each resource $r\in V\cup E$ has a
  finite nonempty list $\mathcal M_r$ of cable types with positive rational
  capacities $u_{ra}>0$ and nonnegative rational prices $b_{ra}\ge 0$. For load
  $Z_r$, the solution selects nonnegative integers $k_{ra}$ satisfying
  $\sum_{a\in\mathcal M_r} k_{ra} u_{ra}\ge Z_r$ and pays
  $\sum_{a\in\mathcal M_r} k_{ra} b_{ra}$.
  \item In the \emph{exact-oracle} model, each
  $C_r\colon [0,D]\to\mathbb R_{\ge 0}$ is nondecreasing, vanishes at $0$, is
  concave or subadditive on the real interval $[0,D]$, and is accessed by an
  oracle returning the exact rational value $C_r(u)\in\mathbb Q_{\ge 0}$ for every
  rational query load $u\in[0,D]\cap\mathbb Q$.
\end{enumerate}

\begin{theorem}[Menus, cables, and oracle cost functions]\label{thm:tariffs}
Undirected nonuniform multicommodity buy-at-bulk admits a deterministic
$O(\log h)$-approximation algorithm for each of the three models above on vertices
and edges, with the following complexity guarantees.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
  \item Finite affine menus run in strongly polynomial time.
  \item Integer cables use strongly polynomial routing arithmetic followed by
  polynomial-time integer division to output binary cable copy counts.
  \item Exact-oracle concave or subadditive real-valued cost functions on $[0,D]$
  with rational oracle answers at rational query loads use at most $h$ oracle
  queries per resource and strongly polynomial arithmetic excluding oracle
  evaluation, with bit lengths polynomial in the input and oracle answers.
\end{enumerate}
\end{theorem}
\begin{proof}
We prove Part~(a) by reducing to \Cref{thm:rounding}, then reduce Parts~(b)
and~(c) to Part~(a).

For Part~(a), every menu cost function $C_r$ is subadditive on $[0,\infty)$.
For any $x,y>0$, let $a_1,a_2\in\mathcal M_r$ attain $C_r(x)$ and $C_r(y)$. Swapping
$x$ and $y$ if needed, assume $\ell_{ra_1}\le\ell_{ra_2}$. Since $b_{ra_2}\ge 0$,
\begin{equation*}
  C_r(x+y) \le b_{ra_1} + \ell_{ra_1}(x+y)
  = (b_{ra_1} + \ell_{ra_1} x) + \ell_{ra_1} y
  \le C_r(x) + (b_{ra_2} + \ell_{ra_2} y) = C_r(x) + C_r(y),
\end{equation*}
and subadditivity holds trivially when $x=0$ or $y=0$ because $C_r(0)=0$.

Build the subdivided graph $G_{\mathrm{sub}}=(V_{\mathrm{sub}},E_{\mathrm{sub}})$
from $G=(V,E)$ by subdividing each edge $e=uv\in E$ with a degree-two vertex
$v_e$. Then $V_{\mathrm{sub}}=V\cup\{v_e : e\in E\}$ identifies every vertex of
$G_{\mathrm{sub}}$ with a unique resource $r\in V\cup E$, and $G_{\mathrm{sub}}$
is bipartite between $V$ and $\{v_e : e\in E\}$. Assign the single free option
$(0,0)$ to any unweighted resource, and form a two-parameter node-cost graph
$G'=(V',E')$ from $G_{\mathrm{sub}}$ as follows.
\begin{itemize}
  \item Replace each resource vertex $r\in V_{\mathrm{sub}}$ (including every
  subdivision vertex $v_e$) by one copy vertex $w_{r,a}$ for each option
  $a\in\mathcal M_r$, with buying price $b_{ra}$ and length $\ell_{ra}$.
  \item Across every adjacency $r_1 r_2\in E_{\mathrm{sub}}$, join the copy set
  $\{w_{r_1,a} : a\in\mathcal M_{r_1}\}$ to $\{w_{r_2,a'} : a'\in\mathcal M_{r_2}\}$
  by all pairs.
  \item For each request $i\in[h]$, attach two fresh free zero-length terminal
  vertices $s'_i$ adjacent to every copy $w_{s_i,a}$ ($a\in\mathcal M_{s_i}$) and
  $t'_i$ adjacent to every copy $w_{t_i,a}$ ($a\in\mathcal M_{t_i}$), and replace
  $(s_i,t_i)$ by $(s'_i,t'_i)$. Give all edges of $G'$ price $0$ and length $0$.
\end{itemize}
Then $|V'|=2h+\sum_{r\in V\cup E}|\mathcal M_r|$ and
$|E'|=\sum_{e=uv\in E}|\mathcal M_e|(|\mathcal M_u|+|\mathcal M_v|)
+\sum_{i=1}^h(|\mathcal M_{s_i}|+|\mathcal M_{t_i}|)$, both polynomial in $|V|$,
$|E|$, $h$, and $\sum_{r\in V\cup E}|\mathcal M_r|$, while the number of requests
stays $h$.

Let $\OPT_{\mathrm{menu}}$ be the optimal integral menu cost in $G$, and let
$\OPT(G')$ be the optimal integral two-parameter cost in $G'$. Given an optimal
routing $\{P_i^*\}_{i=1}^h$ in $G$ with loads $Z_r^*$, pick one optimal option
$a^*(r)\in\mathcal M_r$ minimizing $b_{ra}+\ell_{ra}Z_r^*$ for each resource $r$
with $Z_r^*>0$. Subdividing each $P_i^*$ into a simple path in $G_{\mathrm{sub}}$,
replacing each resource vertex $r$ by the single copy $w_{r,a^*(r)}$, and
attaching $s'_i$ and $t'_i$ yields simple $s'_i$--$t'_i$ paths in $G'$ of exact
cost $\OPT_{\mathrm{menu}}$, proving $\OPT(G')\le\OPT_{\mathrm{menu}}$.

Apply \Cref{thm:rounding} to $G'$ in deterministic strongly polynomial time to
obtain simple $s'_i$--$t'_i$ paths $\{P'_i\}_{i=1}^h$ in $G'$ of total cost at
most $C_0 H\,\OPT(G')\le C_0 H\,\OPT_{\mathrm{menu}}$. Define the projection
$\pi\colon V'\to V_{\mathrm{sub}}$ by setting $\pi(w_{r,a}):=r$ for every
$r\in V_{\mathrm{sub}}$ and $a\in\mathcal M_r$, and setting $\pi(s'_j):=s_j$ and
$\pi(t'_j):=t_j$ for \emph{every} request $j\in[h]$ (including free terminals of
other requests that may occur internally on $P'_i$). Every edge $xy\in E'$
satisfies either $\pi(x)=\pi(y)$ (between a free terminal and an option copy at
its endpoint) or $\pi(x)\pi(y)\in E_{\mathrm{sub}}$ (between copies across an edge
of $G_{\mathrm{sub}}$).

For each $i\in[h]$, apply $\pi$ to the vertex sequence of $P'_i$, collapse
consecutive identical vertices to obtain an $s_i$--$t_i$ walk in
$G_{\mathrm{sub}}$, and erase cycles in $G_{\mathrm{sub}}$ to obtain a simple
$s_i$--$t_i$ path $P_i^{\mathrm{sub}}$ in $G_{\mathrm{sub}}$. Only then suppress
every subdivision vertex $v_e$ on $P_i^{\mathrm{sub}}$ back to edge $e\in E$.
Because $G_{\mathrm{sub}}$ is bipartite between $V$ and $\{v_e : e\in E\}$,
$s_i,t_i\in V$, and each $v_e$ has degree $2$ joining the two endpoints of $e$,
suppressing subdivision vertices produces a simple $s_i$--$t_i$ path $P_i$ in $G$
whose set of used vertices and edges is exactly $V(P_i^{\mathrm{sub}})$.

We verify that every resource $r\in V(P_i^{\mathrm{sub}})$ has at least one option
copy $w_{r,a}$ visited by $P'_i$. Since $V(P_i^{\mathrm{sub}})\subseteq\pi(V(P'_i))$,
some vertex $x\in V(P'_i)$ satisfies $\pi(x)=r$. If $x$ is a copy $w_{r,a}$, we
are done. Otherwise $x$ is a free terminal $s'_j$ or $t'_j$ with $r=\pi(x)\in V$.
Because $s'_i\neq t'_i$, the path $P'_i$ has at least one edge, so $x$ has a
neighbor $y$ on $P'_i$. Every neighbor of $s'_j$ or $t'_j$ in $G'$ is an option
copy $w_{r,a}$ of $r$, so $P'_i$ visits $y=w_{r,a}$.

For each $i\in[h]$ and each resource $r\in P_i$, assign request $i$'s demand
$\delta_i$ to one visited copy $a(i,r)\in\mathcal M_r$ with
$w_{r,a(i,r)}\in V(P'_i)$. For any resource $r\in V\cup E$ with positive load
$Z_r>0$ in $\{P_i\}$, set $X_a:=\sum_{i:\, r\in P_i,\, a(i,r)=a}\delta_i$ for each
$a\in\mathcal M_r$, so $\sum_{a:\, X_a>0} X_a = Z_r$. Every copy $w_{r,a}$ with
$X_a>0$ is visited by at least one path $P'_i$ and carries load at least $X_a$ in
$\{P'_i\}$, so by definition and subadditivity of $C_r$, the cost of $\{P'_i\}$ on
copies of $r$ is at least
\begin{equation*}
  \sum_{a\in\mathcal M_r:\, X_a>0} (b_{ra} + \ell_{ra} X_a)
  \ge \sum_{a\in\mathcal M_r:\, X_a>0} C_r(X_a)
  \ge C_r\!\left(\sum_{a\in\mathcal M_r:\, X_a>0} X_a\right) = C_r(Z_r).
\end{equation*}
Summing over all $r\in V\cup E$ proves that $\{P_i\}$ has menu cost at most
$C_0 H\,\OPT_{\mathrm{menu}}$.

For Part~(b), let $K_r(z)$ be the minimum cost of installing integer cables at
resource $r$ to support load $z\ge 0$. Form a finite affine menu $M_r$ with options
$(b_{ra},\, b_{ra}/u_{ra})$ for $a\in\mathcal M_r$, so $M_r(0)=0$ and
$M_r(z)=\min_{a\in\mathcal M_r} b_{ra}(1+z/u_{ra})$ for $z>0$. We verify
$K_r(z)\le M_r(z)\le 2K_r(z)$ for every $z\ge 0$ (equality holds at $z=0$). Fix
$z>0$. For every $a\in\mathcal M_r$, installing $\lceil z/u_{ra}\rceil$ copies of
type $a$ covers load $z$ at cost $b_{ra}\lceil z/u_{ra}\rceil\le b_{ra}(1+z/u_{ra})$,
giving $K_r(z)\le M_r(z)$. Conversely, let $\{k_{ra}\}$ be an optimal integer
installation for load $z>0$ of cost $K_r(z)=\sum_a k_{ra} b_{ra}$. Pick a used
type $a^*$ ($k_{ra^*}\ge 1$) minimizing $b_{ra}/u_{ra}$. Then
$b_{ra^*}\le k_{ra^*} b_{ra^*}\le K_r(z)$ and
\begin{equation*}
  \frac{b_{ra^*}}{u_{ra^*}} z
  \le \frac{b_{ra^*}}{u_{ra^*}} \sum_{a:\, k_{ra}\ge 1} k_{ra} u_{ra}
  \le \sum_{a:\, k_{ra}\ge 1} k_{ra} \frac{b_{ra}}{u_{ra}} u_{ra} = K_r(z).
\end{equation*}
Adding these two bounds gives $M_r(z)\le b_{ra^*}(1+z/u_{ra^*})\le 2K_r(z)$.

Running Part~(a) on the menus $M_r$ uses strongly polynomial routing arithmetic
and returns simple paths $\{P_i\}_{i=1}^h$ with loads $Z_r$ satisfying
$\sum_r M_r(Z_r)\le C_0 H\,\OPT_M\le 2C_0 H\,\OPT_{\mathrm{cable}}$. For each
resource $r$ with $Z_r>0$, pick $a^*\in\mathcal M_r$ minimizing
$b_{ra}(1+Z_r/u_{ra})$ and install $\lceil Z_r/u_{ra^*}\rceil$ copies of type
$a^*$, paying at most $M_r(Z_r)$ at resource $r$. Outputting each binary copy
count $\lceil Z_r/u_{ra^*}\rceil$ takes polynomial bit time by ordinary integer
division.

For Part~(c), every nondecreasing concave function $C_r\colon [0,D]\to\mathbb R_{\ge 0}$ with
$C_r(0)=0$ is subadditive on $[0,D]$. For real $x,y>0$ with $x+y\le D$, concavity
gives $C_r(x)=C_r(\frac{x}{x+y}(x+y)+\frac{y}{x+y}\cdot 0)\ge \frac{x}{x+y}C_r(x+y)$
and $C_r(y)\ge \frac{y}{x+y}C_r(x+y)$, and adding gives
$C_r(x)+C_r(y)\ge C_r(x+y)$. One reduction therefore handles both classes.

Sort the demands as $0<w_1\le w_2\le\dots\le w_h$, set $S_0:=0$ and
$S_j:=\sum_{k=1}^j w_k$ ($1\le j\le h$), and define $a_j:=\max\{w_j,S_{j-1}\}$.
Each $a_j$ is a positive rational in $(0,D]\cap\mathbb Q$ satisfying
$S_j=S_{j-1}+w_j\le 2a_j$. Every positive subset sum $u=\sum_{i\in I}\delta_i$
($\varnothing\neq I\subseteq[h]$) lies in $[a_j,S_j]$ for the smallest index
$j\in[h]$ with $S_j\ge u$. Indeed, $u>S_{j-1}$ (for $j=1$ since $u>0$, and for
$j\ge 2$ by minimality of $j$), so $I$ cannot consist solely of the $j-1$ smallest
demands and therefore contains a demand of size at least $w_j$, giving
$u\ge\max\{w_j,S_{j-1}\}=a_j$.

Let $\mathcal T:=\{a_1,\dots,a_h\}$ (removing duplicates), so $|\mathcal T|\le h$.
For each resource $r\in V\cup E$, query the oracle at every rational load
$t\in\mathcal T$ (at most $h$ queries per resource) to receive the exact rational
value $C_r(t)\in\mathbb Q_{\ge 0}$, and build the finite affine menu $M_r$ with
options $(C_r(t),\, C_r(t)/t)$ for $t\in\mathcal T$, so
$M_r(u)=\min_{t\in\mathcal T} C_r(t)(1+u/t)$ for $u>0$ and $M_r(0)=0$.
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
  \item For every real $u\in(0,D]$, we have $C_r(u)\le M_r(u)$. Given
  $t\in\mathcal T$, set $k:=\lceil u/t\rceil\ge 1$ and write $u=x_1+\dots+x_k$
  with $x_1=\dots=x_{k-1}=t$ and $x_k=u-(k-1)t\in(0,t]$. Because every partial sum
  lies in $[0,D]$, repeated subadditivity and monotonicity on $[0,D]$ give
  $C_r(u)\le (k-1)C_r(t)+C_r(x_k)\le k C_r(t)\le (1+u/t)C_r(t)$. Taking the
  minimum over $t\in\mathcal T$ gives $C_r(u)\le M_r(u)$.
  \item For every positive subset sum $u$ of the demands, $M_r(u)\le 3C_r(u)$.
  Pick $j\in[h]$ with $u\in[a_j,S_j]$ and set $t:=a_j\in\mathcal T$. Then
  $t\le u\le S_j\le 2t$, so monotonicity gives $C_r(t)\le C_r(u)$ and
  $M_r(u)\le C_r(t)(1+u/t)\le 3C_r(u)$.
\end{enumerate}

Every load $Z_r$ in any integral routing is a subset sum of demands in $[0,D]$, so
$\OPT_M\le 3\OPT_C$. Running Part~(a) on the menus $M_r$ yields simple paths
$\{P_i\}_{i=1}^h$ whose true cost satisfies
\begin{equation*}
  \sum_{r\in V\cup E} C_r(Z_r) \le \sum_{r\in V\cup E} M_r(Z_r)
  \le C_0 H\,\OPT_M \le 3 C_0 H\,\OPT_C.
\end{equation*}
Each menu has at most $h$ options and every query point $a_j$ is a sum of input
demands of polynomial bit length. Excluding oracle evaluation, the algorithm uses
at most $h$ queries per resource and strongly polynomial arithmetic in $|V|$,
$|E|$, and $h$, with bit lengths polynomial in the input and oracle answers.
\end{proof}

\section*{AI Acknowledgement}
OpenAI's GPT Astra helped develop some proofs and contributed to the writing
and exposition, with additional assistance from Gemini Argon, Gemini 4 Neon,
and Claude Opus. The authors are responsible for the correctness of the results
and the final content of the paper. Lean files are available on GitHub at
\url{https://github.com/igholami/buy-at-bulk-lean}.

\newcommand{\etalchar}[1]{$^{#1}$}

\appendix
\section{Node-cost lower bounds and Set Cover hardness}
\label{sec:node-lower}

For completeness, this appendix gives the standard Set Cover arguments for the
node-cost model. They use the classical reduction to single-sink node-weighted
Steiner tree~\cite{KR95} with unit demands and all vertex and edge lengths equal
to zero. \Cref{prop:node-hardness} shows that our $O(\log h)$ approximation ratio
in \Cref{thm:approximation} is computationally optimal up to constant factors
for the full model with node buying costs unless $\mathsf{P}=\mathsf{NP}$, and
\Cref{thm:node-lower} retains the elementary $\Omega(\log h)$ integrality-gap
bound for the natural node-cost LP.

\begin{proposition}[Approximation hardness for node costs]\label{prop:node-hardness}
For every fixed $\varepsilon\in(0,1)$, there is no polynomial-time
$(1-\varepsilon)\ln h$-approximation algorithm for undirected nonuniform
buy-at-bulk network design with node buying costs unless $\mathsf{P}=\mathsf{NP}$.
This hardness already holds with a common sink, unit demands, unit buying prices
on paid vertices, and all edge buying prices and all vertex and edge lengths equal
to zero.
\end{proposition}
\begin{proof}
Given an unweighted Set Cover instance $(U,\mathcal S)$ with universe
$U=\{1,\dots,h\}$ and a family $\mathcal S$ of nonempty subsets of $U$, build an
undirected node-cost instance as follows. Create a root $r$, one \emph{set vertex}
$v_S$ for each $S\in\mathcal S$, and one \emph{element terminal} $t_e$ for each
$e\in U$. Join $r$ to every $v_S$, and join $v_S$ to $t_e$ whenever $e\in S$. Give
every set vertex $v_S$ buying price $1$, and give $r$, every $t_e$, and every edge
buying price $0$. Set all vertex and edge lengths to $0$. Create one unit-demand
request $(t_e,r)$ for each $e\in U$, so the number of requests equals the universe
size $h$.

If $\mathcal C\subseteq\mathcal S$ covers $U$, then routing each $(t_e,r)$ along
$(t_e,v_S,r)$ for a set $S\in\mathcal C$ containing $e$ buys only set vertices in
$\mathcal C$ and has cost at most $|\mathcal C|$. Conversely, let
$\{P_e\}_{e\in U}$ be any integral routing and let $V_{\mathrm{bought}}$ be the
set of vertices used by at least one path. For each $e\in U$, every neighbor of
$t_e$ is a set vertex $v_S$ with $e\in S$, so the first vertex after $t_e$ on
$P_e$ is a bought set vertex $v_S\in V_{\mathrm{bought}}$ containing $e$ (even if
$P_e$ later passes through other element terminals). Thus
$\mathcal C:=\{S\in\mathcal S : v_S\in V_{\mathrm{bought}}\}$ is a set cover of
size $|\mathcal C|=b(V_{\mathrm{bought}})$, equal to the routing cost.

The reduction runs in polynomial time, preserves the exact integral optimum, and
sets the request count equal to the universe size $h$. By Dinur and
Steurer~\cite[Corollary~1.5]{DS14}, for every fixed $\varepsilon\in(0,1)$ it is
$\mathsf{NP}$-hard to approximate Set Cover within $(1-\varepsilon)\ln n_{\mathrm{sc}}$,
where $n_{\mathrm{sc}}$ denotes the size of the Set Cover instance. Because
$n_{\mathrm{sc}}\ge h$, we have
$(1-\varepsilon)\ln h\le (1-\varepsilon)\ln n_{\mathrm{sc}}$, so any
polynomial-time $(1-\varepsilon)\ln h$-approximation algorithm for the node-cost
buy-at-bulk problem would also approximate Set Cover within
$(1-\varepsilon)\ln n_{\mathrm{sc}}$, implying $\mathsf{P}=\mathsf{NP}$.
\end{proof}

The scopes of \Cref{prop:node-hardness} and \Cref{thm:tight-gap} differ sharply.
\Cref{prop:node-hardness} gives computational approximation hardness for the full
model allowing node buying costs, whereas for edge costs alone (where zero-length
buy-at-bulk is Steiner forest and admits a constant-factor approximation)
\Cref{thm:tight-gap} bounds the integrality gap of the natural LP rather than
computational approximability.

For completeness, we also retain the elementary Set Cover LP integrality gap using
all $k$-subsets of $[2k]$ (see Vondr{\'a}k~\cite{Vondrak05}), embedded via the
same reduction~\cite{KR95}.

\begin{proposition}[Node-cost LP integrality gap]\label{thm:node-lower}
For every integer $h\ge 2$, there is a common-sink, unit-demand, zero-length
node-cost instance with $h$ requests whose natural affine LP
(\Cref{def:natural-lp}) integrality gap is strictly greater than
$\frac{1}{4}\log h$.
\end{proposition}
\begin{proof}
Fix an integer $k\ge 1$, let $\mathcal A_k:=\{A\subseteq[2k] : |A|=k\}$, and set
$h_k:=|\mathcal A_k|=\binom{2k}{k}$. Create a root $s$, paid vertices
$v_1,\dots,v_{2k}$ of buying price $1$, and a terminal $t_A$ for each
$A\in\mathcal A_k$. Add edges $\{sv_j : j\in[2k]\}\cup\{v_j t_A :
A\in\mathcal A_k,\ j\in A\}$, give $s$, every $t_A$, and every edge buying price
$0$, and set all vertex and edge lengths to $0$. Introduce one unit-demand request
$(s,t_A)$ for every $A\in\mathcal A_k$. We prove
\begin{equation}\label{eq:node-gap-optima}
  \LP = 2 \qquad\text{and}\qquad \OPT = k + 1.
\end{equation}

Setting $x_{v_j}=1/k$ for all $j\in[2k]$, opening all free resources to $1$, and
sending $1/k$ units along each path $(s,v_j,t_A)$ with $j\in A$ is feasible for
\Cref{def:natural-lp} and costs $2k(1/k)=2$, so $\LP\le 2$. Conversely, for any
feasible LP solution $(x,f)$, every simple $s$--$t_A$ path $P\in\mathcal P_A$ ends
at $t_A$ and therefore visits at least one neighbor $v_j$ with $j\in A$. Hence
\begin{equation}\label{eq:node-gap-cover}
  \sum_{j\in A} x_{v_j}
  \ge \sum_{j\in A} \sum_{\substack{P\in\mathcal P_A\\ v_j\in P}} f_{AP}
  = \sum_{P\in\mathcal P_A} f_{AP}\,\bigl|\{j\in A : v_j\in P\}\bigr|
  \ge \sum_{P\in\mathcal P_A} f_{AP} = 1.
\end{equation}
Each $j\in[2k]$ lies in $\binom{2k-1}{k-1}=h_k/2$ sets $A\in\mathcal A_k$, so
summing \eqref{eq:node-gap-cover} over all $A\in\mathcal A_k$ yields
$(h_k/2)\sum_{j=1}^{2k} x_{v_j}\ge h_k$ and hence $\LP=2$.

For $\OPT$, let $C:=\{j\in[2k] : v_j\text{ is bought}\}$. Connectivity requires
$C\cap A\neq\varnothing$ for all $A\in\mathcal A_k$, which holds if and only if
$|C|\ge k+1$. Conversely, buying any $k+1$ paid vertices connects every $t_A$ to
$s$ via a two-edge path, establishing $\OPT=k+1$ and \eqref{eq:node-gap-optima}.

For any prescribed $h\ge 2$, choose the largest integer $k\ge 1$ with $h_k\le h$
(possible since $h_1=2\le h$) and repeat one request until there are $h$ requests.
Neither optimum changes because all lengths are $0$. Maximality of $k$ gives
$h<h_{k+1}=\binom{2k+2}{k+1}\le 2^{2k+2}$. Taking base-$2$ logarithms and applying
\eqref{eq:node-gap-optima} gives $\OPT/\LP=(k+1)/2>\frac{1}{4}\log h$. Applying
the dummy-leaf step of \Cref{lem:node-reduction} preserves both optima if distinct
terminal leaves are desired.
\end{proof}

\end{document}